\documentclass{article}
\usepackage[english]{babel}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{times}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{thm}{Theorem}[section]
\newtheorem{conj}[thm]{Conjecture}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{claim}{Claim}
\AtBeginDocument{}
\newtheorem{problem}[thm]{Problem}

\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\CN}{\mathcal N}
\newcommand{\cM}{\mathcal M}
\newcommand{\cS}{\mathcal S}
\newcommand{\cE}{\mathcal E}
\newcommand{\oL}{\overline L}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\tr}{tr}

\title{\bfseries Spanning universality in bijumbled graphs}
\author{Jiadong Wu\thanks{Department of Mathematics, Shanghai University, Shanghai 200444, P.R. China. Email: 1753381890@qq.com.}
}
\date{}

\begin{document}
\maketitle

\begin{abstract}
An $n$-vertex graph is \emph{$\Delta$-universal} if it contains a copy of every graph on at most $n$ vertices with maximum degree at most $\Delta$.
For $0<p\le1$ and $\beta\ge0$, a graph $G$ is \emph{$(p,\beta)$-bijumbled} if $\bigl|e_G(U,W)-p|U||W|\bigr|\le\beta\sqrt{|U||W|}$ for all $U,W\subseteq V(G)$.
Here $e_G(U,W)$ is the number of edges between $U$ and $W$, where every edge with both endpoints in $U\cap W$ is counted twice.
Let $\Delta\ge2$ be an integer and let $a>0$.
Morris [J. Eur. Math. Soc. 27 (2025) 801--875] conjectured that there exists $\eps=\eps(a,\Delta)>0$ such that every $n$-vertex $(p,\beta)$-bijumbled graph with minimum degree at least $apn$ and $\beta\le\eps p^\Delta n$ is $\Delta$-universal.

In this paper, we prove this conjecture.
In particular, for every integer $\Delta\ge2$ there exists $\eps_\Delta>0$ such that every $(n,d,\lambda)$-graph with $d\ge1$ and $\lambda\le\eps_\Delta\frac{d^\Delta}{n^{\Delta-1}}$ is $\Delta$-universal.
The proof combines random embeddings, spectral and second-moment estimates, and list matchings with the clique-factor theorem of Morris.

\medskip
\noindent\textbf{Keywords:} pseudorandom graph; bijumbled graph; universality; spanning subgraph; bounded degree

\medskip
\noindent\textbf{AMS (2020) subject classification:} 05C35; 05C48; 05C60
\end{abstract}

\section{Introduction}\label{sec:intro}

A central theme in extremal and probabilistic combinatorics is to find sufficient conditions that force a graph $G$ to contain a given spanning subgraph.
Typical examples are Hamilton cycles and \emph{$K_r$-factors}, where a $K_r$-factor is a collection of vertex-disjoint copies of $K_r$ covering all vertices.
Kirkpatrick and Hell~\cite{KH} proved that deciding the existence of a $K_r$-factor is NP-complete for every $r\ge3$.
Hence research has focused on conditions that are easy to verify.

A natural condition of this type is a lower bound on the minimum degree.
Let $G$ be an $n$-vertex graph with minimum degree $\delta(G)$.
Hajnal and Szemer\'edi~\cite{HS} proved that, if $r\mid n$ and $\delta(G)\ge\bigl(1-\frac1r\bigr)n$, then $G$ contains a $K_r$-factor.
The case $r=3$ is an earlier theorem of Corr\'adi and Hajnal~\cite{CH}.
The same question arises for all spanning subgraphs of bounded maximum degree.
For an integer $\Delta\ge2$, we call $G$ \emph{$\Delta$-universal} if it contains a copy of every graph on at most $n$ vertices with maximum degree at most $\Delta$.
Bollob\'as and Eldridge~\cite{BE} and, independently, Catlin~\cite{Catlin} conjectured that $G$ is $\Delta$-universal whenever $\delta(G)\ge\frac{\Delta n-1}{\Delta+1}$.
This conjecture extends the Hajnal--Szemer\'edi theorem, as the two degree conditions are equivalent when $r=\Delta+1$ divides $n$.
Aigner and Brandt~\cite{AB} confirmed it for $\Delta=2$, see also~\cite{AF} for large $n$.
For $\Delta=3$ and large $n$, Csaba, Shokoufandeh and Szemer\'edi~\cite{CSS} settled the conjecture by means of the blow-up lemma~\cite{KSSblowup}.
Recent preprints of Kim and Liu~\cite[Theorem~1.3]{KLpacking} and of Lin and Yang~\cite[Theorem~1.1]{LY} establish it for every fixed $\Delta$ and all sufficiently large $n$.

The extremal graphs for the Hajnal--Szemer\'edi theorem are highly structured.
Hence much sparser graphs are expected to be $\Delta$-universal if their edges are well distributed.
This leads to \emph{pseudorandom graphs}, whose study was initiated by Thomason~\cite{Th1,Th2}.
See~\cite{KSsurvey} for a survey.

All graphs in this paper are finite and simple.
For a graph $G$ and sets $U,W\subseteq V(G)$, we write $e_G(U,W)$ for the number of edges between $U$ and $W$, where every edge with both endpoints in $U\cap W$ is counted twice.
Throughout the paper, we assume that $0<p\le1$ and $\beta\ge0$.
A graph $G$ is \emph{$(p,\beta)$-bijumbled} if
\[
 \bigl|e_G(U,W)-p|U||W|\bigr|\le\beta\sqrt{|U||W|}
\]
for all $U,W\subseteq V(G)$.
An \emph{$(n,d,\lambda)$-graph} is a $d$-regular graph on $n$ vertices with adjacency eigenvalues $d=\lambda_1\ge\lambda_2\ge\cdots\ge\lambda_n$ such that $|\lambda_i|\le\lambda$ for every $i\ge2$.
Here the eigenvalues are listed with multiplicity.
For $d\ge1$, the expander mixing lemma~\cite{KSsurvey} implies that every $(n,d,\lambda)$-graph is $(d/n,\lambda)$-bijumbled.
An $(n,d,\lambda)$-graph with $\lambda=\Theta(\sqrt d)$ is called \emph{optimally pseudorandom}.

A basic question is how small $\beta$ must be to force a given subgraph in a $(p,\beta)$-bijumbled graph.
For a single copy of $K_r$, the condition $\beta=o(p^{r-1}n)$ is sufficient, see~\cite{Morris}.
This is best possible for $r=3$.
Indeed, Alon~\cite{Alon} constructed triangle-free $(n,d,\lambda)$-graphs with $d=\Theta(n^{2/3})$ and $\lambda=\Theta(n^{1/3})$.
Krivelevich, Sudakov and Szab\'o~\cite{KSS} extended this to larger degrees, with $\lambda=\Theta(p^2n)$ for $p=d/n$.

Spanning subgraphs are more difficult to find, because every vertex has to be covered.
In the case of Hamilton cycles, Krivelevich and Sudakov~\cite{KSham} conjectured that every $(n,d,\lambda)$-graph with $\lambda\le\eps d$ is Hamiltonian for some absolute constant $\eps>0$.
Their conjecture was recently confirmed by Dragani\'c et al.~\cite{DMMPS}.
For triangle factors, Krivelevich, Sudakov and Szab\'o~\cite{KSS} conjectured that $\lambda\le\eps p^2n$ with $p=d/n$ is enough when $3\mid n$.
Up to a constant factor, this is the same condition as for a single triangle.
They verified the existence of a triangle factor under the stronger assumption $\lambda\le\eps\frac{p^3n}{\log n}$.
Allen et al.~\cite{ABHKPpowers} relaxed this assumption to $\lambda\le\eps p^{\frac52}n$, and Nenadov~\cite{Nenadov} came within a logarithmic factor of the conjecture with $\lambda\le\eps\frac{p^2n}{\log n}$.
Related results on larger cliques and on near-perfect clique factors can be found in~\cite{HKMP,HKP}.
Finally, Morris~\cite{Morris} removed the logarithmic factor and solved the problem for all cliques.

\begin{thm}[Morris~{\cite[Theorem~1.4]{Morris}}]\label{thm:morris}
For every integer $r\ge3$ and every $a>0$, there exists $\eps>0$ with the following property.
Let $G$ be an $n$-vertex $(p,\beta)$-bijumbled graph with $r\mid n$, $\delta(G)\ge apn$ and $\beta\le\eps p^{r-1}n$.
Then $G$ contains a $K_r$-factor.
\end{thm}

For $\Delta$-universality, the sparse blow-up lemma of Allen et al.~\cite{ABHKPblowup} previously required $\delta(G)\ge\frac{pn}2$ and a bound on $\beta$ of order $p^{\max\{4,\frac{3\Delta+1}2\}}n$.
For $\Delta=2$ and large $n$, Han et al.~\cite{HKMP2} proved that $\delta(G)\ge apn$ and $\beta\le\eps\frac{p^2n}{\log n}$ force $2$-universality, where $\eps>0$ depends only on $a$.
Morris~\cite[Corollary~1.5]{Morris} removed the logarithmic factor and showed that $\beta\le\eps p^2n$ is already sufficient.

Recall that, in the dense setting, the Hajnal--Szemer\'edi theorem and the conjecture of Bollob\'as, Eldridge and Catlin give the same minimum degree condition $\delta(G)\ge\frac{\Delta n}{\Delta+1}$ for $K_{\Delta+1}$-factors and for $\Delta$-universality when $\Delta+1$ divides $n$.
Motivated by this, Morris~\cite{Morris} conjectured that, in bijumbled graphs, the conditions of Theorem~\ref{thm:morris} with $r=\Delta+1$ also guarantee $\Delta$-universality.
This would extend his result for $\Delta=2$ to every fixed $\Delta$.

\begin{conj}[Morris~{\cite[Conjecture~9.1]{Morris}}]\label{conj:morris}
For every integer $\Delta\ge2$ and every $a>0$, there exists $\eps>0$ such that the following holds for all $0<p\le1$.
Every $n$-vertex $(p,\beta)$-bijumbled graph $G$ with $\delta(G)\ge apn$ and $\beta\le\eps p^\Delta n$ is $\Delta$-universal.
\end{conj}

In this paper, we prove Conjecture~\ref{conj:morris}.

\begin{thm}\label{thm:main}
For every integer $\Delta\ge2$ and every $a>0$, there exists $\eps>0$ with the following property.
Let $G$ be an $n$-vertex $(p,\beta)$-bijumbled graph with $0<p\le1$.
If $\delta(G)\ge apn$ and $\beta\le\eps p^\Delta n$, then $G$ is $\Delta$-universal.
\end{thm}

Theorem~\ref{thm:main} generalizes Theorem~\ref{thm:morris}, since a $K_r$-factor is an $(r-1)$-regular graph on $n$ vertices.
Under the same conditions on $\delta(G)$ and $\beta$, it yields every $n$-vertex graph with maximum degree at most $r-1$, even if $r\nmid n$.
Hence, up to the value of $\eps$, the condition for $K_{\Delta+1}$-factors in bijumbled graphs is already sufficient for $\Delta$-universality.
The same phenomenon occurs for two other classes of host graphs.
For graphs of large minimum degree, it is the content of the conjecture of Bollob\'as, Eldridge and Catlin mentioned above.
For the binomial random graph $G(n,p)$, a recent preprint of Han and Zhan~\cite[Corollary~1.3]{HZ} reports that the thresholds for a $K_{\Delta+1}$-factor and for $\Delta$-universality have the same order.

As noted by Morris~\cite{Morris}, some control of the minimum degree is needed, because bijumbledness alone allows isolated vertices.
Applying Theorem~\ref{thm:main} with $p=d/n$, $\beta=\lambda$ and $a=1$, we obtain the following corollary.

\begin{cor}\label{cor:ndl}
For every integer $\Delta\ge2$, there exists $\eps>0$ such that every $(n,d,\lambda)$-graph with $d\ge1$ and
\[
 \lambda\le\eps\,\frac{d^{\Delta}}{n^{\Delta-1}}
\]
is $\Delta$-universal.
\end{cor}

In particular, suppose that $K>0$ and that $\eps$ is as in Corollary~\ref{cor:ndl}.
Then every $(n,d,\lambda)$-graph with $\lambda\le K\sqrt d$ and $d\ge\bigl(\frac K\eps\bigr)^{\frac2{2\Delta-1}}n^{1-\frac1{2\Delta-1}}$ is $\Delta$-universal.

For $\Delta=2$, the triangle-free constructions in~\cite{Alon,KSS} show that the bound on $\beta$ in Theorem~\ref{thm:main} is sharp up to a constant factor.
For $\Delta=3$, the same conclusion follows from a recent preprint of Han, Ihringer and Van Maldeghem~\cite[Theorem~1.1]{HIVM}.
Indeed, they constructed $K_4$-free $(n,d,\lambda)$-graphs with $d=\Theta(n^{4/5})$ and $\lambda=O(\sqrt d)$.
For $p=d/n$, these graphs have minimum degree $pn$ and are $(p,O(p^3n))$-bijumbled.
However, they are not $3$-universal, since they contain no copy of $K_4$.
Larger values of $\Delta$ are discussed in Section~\ref{sec:remarks}.

The paper is organized as follows.
Section~\ref{sec:moment} states the results of others that we use and proves some spectral, counting, second-moment and list-matching lemmas.
In Section~\ref{sec:boundary}, we consider target graphs that have no $K_{\Delta+1}$ component.
In Section~\ref{sec:main}, we combine this case with Theorem~\ref{thm:morris} and prove Theorem~\ref{thm:main}.
Section~\ref{sec:remarks} contains concluding remarks and an open problem.

We use standard notation.
For a graph $G$ and a vertex $v\in V(G)$, we denote by $N_G(v)$ the neighborhood of $v$ and by $d_G(v)=|N_G(v)|$ the degree of $v$.
The minimum degree, the maximum degree and the number of edges of $G$ are denoted by $\delta(G)$, $\Delta(G)$ and $e(G)$, respectively.
Subscripts are omitted when they are clear from the context.
For $U\subseteq V(G)$, define $d_G(v,U)=|N_G(v)\cap U|$, and write $G[U]$ for the subgraph induced by $U$.
The common neighborhood of $U$ is $\CN(U)=\bigcap_{u\in U}N_G(u)$, where $\CN(\varnothing)=V(G)$.
A \emph{$K_{\Delta+1}$ component} is a component isomorphic to $K_{\Delta+1}$, and a \emph{non-edge} is a pair of distinct nonadjacent vertices.
As usual, $[r]=\{1,\ldots,r\}$.
Write $x=(1\pm\xi)y$ if $(1-\xi)y\le x\le(1+\xi)y$.
Matrix norms are Euclidean operator norms, and $\preceq$ denotes the positive semidefinite order.
We denote by $I_k$ the identity matrix of order $k$, by $J$ the all-ones matrix and by $\one$ the all-ones vector, where the sizes of $J$ and $\one$ are clear from the context.
The indicator vector of a set $U$ is denoted by $\one_U$.
All asymptotic estimates are uniform in admissible $p$.
All logarithms are natural unless a base is indicated.
Replacing $a$ by $\min\{a,1\}$, we may assume that $0<a\le1$.

\section{Preliminaries}\label{sec:moment}

In this section, we first state the results of others that we use.
We then pass to a host graph of bounded maximum degree.
Finally, we prove the spectral, counting, second-moment and list-matching lemmas that are used in Section~\ref{sec:boundary}.
The first result is a converse of the expander mixing lemma, which we state with an explicit constant.

\begin{lem}[Bilu and Linial~{\cite[Lemma~3.3]{BL}}]\label{lem:BL}
Let $0<\alpha\le d$, and let $M$ be a real symmetric matrix of order $n$.
Suppose that the absolute values of the entries in each row of $M$ sum to at most $d$.
Suppose also that $|\one_U^\top M\one_W|\le\alpha\sqrt{|U||W|}$ for all $U,W\subseteq[n]$.
Then
\[
 \|M\|\le10\alpha\Bigl(1+\log\frac d\alpha\Bigr).
\]
\end{lem}

Bilu and Linial assume the discrepancy condition only for disjoint sets $U$ and $W$, together with a bound on the diagonal entries of $M$.
Their conclusion is $\|M\|=O(\alpha(1+\log(d/\alpha)))$, where the absolute constant is not specified.
We need an explicit constant, and so we include a proof of the above version.

\begin{proof}
Recall that $\|M\|$ is the supremum of $|x^\top My|$ over all unit vectors $x$ and $y$.
We first bound $|x^\top My|$ for unit vectors with nonnegative entries, and then deduce the general case.

Let $x$ and $y$ be unit vectors with nonnegative entries.
Then all entries of $x$ and $y$ lie in $[0,1]$.
For each $i\in[n]$, write $x_i=\sum_{j\ge1}2^{-j}b_{ij}$ with $b_{ij}\in\{0,1\}$, which is a binary expansion of $x_i$.
For $j\ge1$, define $S_j=\{i\in[n]:b_{ij}=1\}$.
In the same way, we obtain sets $T_k\subseteq[n]$ for $k\ge1$ from the entries of $y$.
Thus
\[
 x=\sum_{j\ge1}2^{-j}\one_{S_j},\qquad y=\sum_{k\ge1}2^{-k}\one_{T_k}.
\]
Clearly, $x_i^2\ge\sum_{j\ge1}4^{-j}b_{ij}$ for every $i\in[n]$.
Summing over $i$, we obtain
\[
 \sum_{j\ge1}4^{-j}|S_j|\le\|x\|^2=1.
\]
Similarly, $\sum_{k\ge1}4^{-k}|T_k|\le\|y\|^2=1$.
Choose the smallest nonnegative integer $m$ with $2^m\ge d/\alpha$.
Then $m\le1+\log_2(d/\alpha)$, as $d/\alpha\ge1$.
By the triangle inequality,
\[
 |x^\top My|\le\sum_{j,k\ge1}2^{-j-k}|\one_{S_j}^\top M\one_{T_k}|=\Sigma_1+\Sigma_2+\Sigma_3,
\]
where $\Sigma_1$, $\Sigma_2$ and $\Sigma_3$ are the sums over the pairs $(j,k)$ with $|j-k|\le m$, $j>k+m$ and $k>j+m$, respectively.
We bound these three sums separately.

We first bound $\Sigma_1$.
Set $u_j=2^{-j}\sqrt{|S_j|}$ and $v_k=2^{-k}\sqrt{|T_k|}$.
Then $\sum_ju_j^2\le1$ and $\sum_kv_k^2\le1$.
By the assumption on $M$, we have $2^{-j-k}|\one_{S_j}^\top M\one_{T_k}|\le\alpha u_jv_k$ for all $j$ and $k$.
For every integer $s$ with $|s|\le m$, the Cauchy--Schwarz inequality gives
\[
 \sum_{j-k=s}u_jv_k\le\Bigl(\sum_{j\ge1}u_j^2\Bigr)^{\frac12}\Bigl(\sum_{k\ge1}v_k^2\Bigr)^{\frac12}\le1.
\]
There are $2m+1$ such integers $s$, and hence $\Sigma_1\le(2m+1)\alpha$.

We next bound $\Sigma_2$.
Fix $k\ge1$.
Using $|\one_{S_j}^\top M\one_{T_k}|\le\sum_{h\in T_k}\sum_{i\in S_j}|M_{ih}|$, we obtain
\[
 \sum_{j>k+m}2^{-j}|\one_{S_j}^\top M\one_{T_k}|
 \le\sum_{h\in T_k}\sum_{i=1}^n|M_{ih}|\sum_{j>k+m}2^{-j}b_{ij}
 \le2^{-k-m}\sum_{h\in T_k}\sum_{i=1}^n|M_{ih}|
 \le2^{-k-m}d|T_k|,
\]
where the second inequality holds as $\sum_{j>k+m}2^{-j}=2^{-k-m}$, and the last holds by the symmetry of $M$ and the assumption on its rows.
Multiplying by $2^{-k}$ and summing over $k$, we obtain
\[
 \Sigma_2\le2^{-m}d\sum_{k\ge1}4^{-k}|T_k|\le2^{-m}d\le\alpha,
\]
where the last inequality holds by the choice of $m$.
By the symmetry of $M$, exchanging the roles of $x$ and $y$ gives $\Sigma_3\le\alpha$.
Adding the bounds for $\Sigma_1$, $\Sigma_2$ and $\Sigma_3$, we conclude that all unit vectors $x$ and $y$ with nonnegative entries satisfy
\[
 |x^\top My|\le(2m+3)\alpha\le\gamma,
\]
where $\gamma=\bigl(5+2\log_2(d/\alpha)\bigr)\alpha$.
By scaling, $|x^\top My|\le\gamma\|x\|\|y\|$ for all vectors $x$ and $y$ with nonnegative entries.

Now let $x$ and $y$ be arbitrary unit vectors.
Write $x=x^+-x^-$, where $x^+$ and $x^-$ are the vectors with entries $\max\{x_i,0\}$ and $\max\{-x_i,0\}$, respectively.
Then $\|x^+\|^2+\|x^-\|^2=\|x\|^2=1$.
By the Cauchy--Schwarz inequality, $\|x^+\|+\|x^-\|\le\sqrt2$.
Define $y^+$ and $y^-$ in the same way, so that $\|y^+\|+\|y^-\|\le\sqrt2$.
Expanding $x^\top My=(x^+-x^-)^\top M(y^+-y^-)$ into four terms and applying $|x^\top My|\le\gamma\|x\|\|y\|$ for nonnegative vectors to each of them, we obtain
\[
 |x^\top My|\le\gamma\bigl(\|x^+\|+\|x^-\|\bigr)\bigl(\|y^+\|+\|y^-\|\bigr)\le2\gamma.
\]
Taking the supremum over all unit vectors $x$ and $y$, we obtain
\[
 \|M\|\le2\gamma=\Bigl(10+\frac{4}{\log2}\log\frac d\alpha\Bigr)\alpha\le10\alpha\Bigl(1+\log\frac d\alpha\Bigr),
\]
where the last inequality holds as $4/\log2<10$.
\end{proof}

We also use two concentration inequalities and a trace inequality.

\begin{lem}[Janson, {\L}uczak and Ruci\'nski~{\cite[Theorems~2.1 and~2.10]{JLR}}]\label{lem:hyper}
Let $Y$ be a subset of a finite set $\Omega$, and let $Z$ be a uniformly random subset of $\Omega$ of a fixed size.
Suppose that $X=|Y\cap Z|$ satisfies $\E X>0$.
Then, for every $\rho\ge0$,
\[
 \PP(X\le\E X-\rho)\le\exp\Bigl(-\frac{\rho^2}{2\E X}\Bigr).
\]
\end{lem}

\begin{lem}[Azuma's inequality, see~{\cite[Chapter~2]{JLR}}]\label{lem:azuma}
Let $w>0$, and let $(X_i)_{i=0}^m$ be a submartingale such that $X_0$ is constant and $|X_i-X_{i-1}|\le w$ for every $i\in[m]$.
Then, for every $\rho\ge0$,
\[
 \PP(X_m\le X_0-\rho)\le\exp\Bigl(-\frac{\rho^2}{2mw^2}\Bigr).
\]
\end{lem}

\begin{lem}[Golden~\cite{Golden} and Thompson~\cite{Thompson}]\label{lem:GT}
All real symmetric matrices $M$ and $M'$ of the same order satisfy $\tr e^{M+M'}\le\tr(e^Me^{M'})$.
\end{lem}

We now turn to the host graph.
Let $G$ be an $n$-vertex $(p,\beta)$-bijumbled graph with $0<p\le1$, $\delta(G)\ge apn$ and $\beta\le\eps p^\Delta n$, where $0<\eps\le a/20$.
Taking $U=W=\{v\}$ for a single vertex $v$ in the definition of bijumbledness, we obtain $p\le\beta\le\eps p^\Delta n$.
This implies that $pn\ge1/\eps$, as $\Delta\ge2$.
We use this observation repeatedly and call it the \emph{singleton test}.
Define $L_G=\{v\in V(G):d_G(v)\le2pn\}$, and write $L=L_G$ and $\oL=V(G)\setminus L$.
The next lemma gives a spanning subgraph of bounded maximum degree.

\begin{lem}\label{lem:host-deg}
We have
\begin{equation}\label{eq:exception}
 |\oL|\le\frac{\beta^2}{p^2n}\le\eps^2p^{2\Delta-2}n.
\end{equation}
Moreover, $G$ has a spanning $(p,5\beta)$-bijumbled subgraph $G'$ such that $\frac{apn}2\le d_{G'}(v)\le2pn$ for every vertex $v$.
\end{lem}

\begin{proof}
If $\oL=\varnothing$, then \eqref{eq:exception} is trivial.
If $\oL\ne\varnothing$, then bijumbledness gives
\[
 2pn|\oL|<e_G(\oL,V(G))\le pn|\oL|+\beta\sqrt{n|\oL|},
\]
which yields \eqref{eq:exception}.

By \eqref{eq:exception}, $\eps\le a/20$ and $a\le1$, we have $|\oL|\le apn/4$.
Hence every $v\in\oL$ satisfies
\[
 d_G(v,L)\ge d_G(v)-|\oL|>2pn-\frac{apn}4\ge\frac{apn}2.
\]
We construct a graph $G'$ from $G$ in the following two steps.
First, delete all edges inside $\oL$.
Second, for each $v\in\oL$, keep exactly $\lceil apn/2\rceil$ edges from $v$ to $L$ and delete the others.
The degree of each vertex in $L$ decreases by at most $|\oL|$.
Note that $\lceil apn/2\rceil\le2pn$, as $pn\ge1/\eps\ge20$.
Hence all degrees in $G'$ lie in $[apn/2,2pn]$.

It remains to show that $G'$ is $(p,5\beta)$-bijumbled.
For $U,W\subseteq V(G)$, define
\[
 D(U,W)=e_G(U,W)-e_{G'}(U,W).
\]
This is the decrease in the number of edges between $U$ and $W$ caused by the deletion.
By construction, every deleted edge has at least one endpoint in $\oL$.
Hence
\begin{equation}\label{eq:deleted}
 0\le D(U,W)\le e_G(U\cap\oL,W)+e_G(U,W\cap\oL).
\end{equation}
We now bound the right-hand side of \eqref{eq:deleted}.
For every $U_0\subseteq\oL$, we have $|U_0|\le|\oL|$ and $|W|\le n$, and bijumbledness gives
\[
 e_G(U_0,W)\le p|U_0||W|+\beta\sqrt{|U_0||W|}
 \le \bigl(p\sqrt{|\oL|n}+\beta\bigr)\sqrt{|U_0||W|}
 \le 2\beta\sqrt{|U_0||W|},
\]
where the last inequality holds by \eqref{eq:exception}.
Taking $U_0=U\cap\oL$, we obtain $e_G(U\cap\oL,W)\le2\beta\sqrt{|U||W|}$.
By symmetry, $e_G(U,W\cap\oL)\le2\beta\sqrt{|U||W|}$.
Then \eqref{eq:deleted} gives $D(U,W)\le4\beta\sqrt{|U||W|}$.
By the triangle inequality and the bijumbledness of $G$, it follows that
\[
 \bigl|e_{G'}(U,W)-p|U||W|\bigr|\le\bigl|e_G(U,W)-p|U||W|\bigr|+D(U,W)
 \le5\beta\sqrt{|U||W|}.
\]
So $G'$ is $(p,5\beta)$-bijumbled.
\end{proof}

Until Section~\ref{sec:main}, we replace the host graph by the spanning subgraph $G'$ from Lemma~\ref{lem:host-deg}, and we still denote it by $G$.
The original parameters are denoted by $\beta_{\mathrm{orig}}$ and $\eps_{\mathrm{orig}}$.
From now on, we set $\beta=5\beta_{\mathrm{orig}}$ and $\eps=5\eps_{\mathrm{orig}}$.
Then $\beta\le\eps p^\Delta n$ and $\eps\le a/4$.
The bound \eqref{eq:exception} and the singleton test remain valid.
The set $L$ always refers to the original host graph.
Let $A$ be the adjacency matrix of $G$, and set $B=A-pJ$.
Define
\[
 \Lambda=\|B\|,\qquad q_-=p^{\Delta-1},\qquad q=p^\Delta,\qquad \kappa=10(\Delta+1)\eps\Bigl(1+\log\frac1\eps\Bigr).
\]
For a nonempty set $U\subseteq V(G)$ and $\xi>0$, we denote by $V_\xi(U)$ the set of all vertices $v\in V(G)$ with $\bigl|d_G(v,U)-p|U|\bigr|>\xi p|U|$.

\begin{lem}\label{lem:spectral}
We have
\begin{equation}\label{eq:scales}
 qn\ge2^{-\Delta}n^{\frac13},\qquad
 \sqrt p\,\Lambda\le\kappa qn,\qquad
 \frac{\Lambda}{q_-n}\le\kappa\sqrt p.
\end{equation}
In particular, $\frac{qn}{\log n}\to\infty$ as $n\to\infty$.
Moreover, for every nonempty set $U\subseteq V(G)$ and every $\xi>0$, we have
\begin{equation}\label{eq:bad}
 |V_\xi(U)|\le\frac{2\beta^2}{\xi^2p^2|U|}.
\end{equation}
\end{lem}

\begin{proof}
To prove $qn\ge2^{-\Delta}n^{1/3}$, fix an arbitrary vertex $v$.
Applying bijumbledness to $\{v\}$ and $N(v)$, we obtain $(1-p)\sqrt{d(v)}\le\beta$.
If $p\le1/2$, then $d(v)\ge apn/2$ and $\beta\le\eps p^\Delta n$ yield $p^{2\Delta-1}n\ge a/(8\eps^2)\ge1$.
Hence $p\ge n^{-1/(2\Delta-1)}$, and so $qn\ge n^{(\Delta-1)/(2\Delta-1)}\ge n^{1/3}$.
If $p>1/2$, then $qn\ge2^{-\Delta}n$.

Next, we prove $\sqrt p\,\Lambda\le\kappa qn$.
Set $b=\eps qn$.
Every entry of $B$ has absolute value at most $1$, and so the absolute values of the entries in each row of $B$ sum to at most $n$.
Bijumbledness gives $|\one_U^\top B\one_W|\le\beta\sqrt{|U||W|}\le b\sqrt{|U||W|}$ for all $U,W\subseteq V(G)$.
Applying Lemma~\ref{lem:BL} to $B$ with $\alpha=b$ and $d=n$, we obtain $\Lambda\le10b(1+\log(n/b))$.
Using $\sqrt p\log(1/p)\le1$, we obtain
\[
 \sqrt p\,\Bigl(1+\log\frac nb\Bigr)=\sqrt p\,\Bigl(1+\log\frac1\eps+\Delta\log\frac1p\Bigr)\le(\Delta+1)\Bigl(1+\log\frac1\eps\Bigr).
\]
This proves $\sqrt p\,\Lambda\le\kappa qn$.
Recall that $q=pq_-$.
Dividing by $\sqrt p\,q_-n$, we obtain $\Lambda/(q_-n)\le\kappa\sqrt p$.

Finally, we prove \eqref{eq:bad}.
Fix a nonempty set $U\subseteq V(G)$ and $\xi>0$, and define
\[
 D_+=\{v:d_G(v,U)>(1+\xi)p|U|\},\qquad
 D_-=\{v:d_G(v,U)<(1-\xi)p|U|\}.
\]
Suppose that $D\in\{D_+,D_-\}$ is nonempty.
The differences $d_G(v,U)-p|U|$ with $v\in D$ all have the same sign, and so bijumbledness gives
\[
 \xi p|U||D|\le \bigl|e_G(D,U)-p|D||U|\bigr|
              \le \beta\sqrt{|D||U|}.
\]
Hence $|D|\le\beta^2/(\xi^2p^2|U|)$.
This bound also holds if $D$ is empty.
Note that $V_\xi(U)=D_+\cup D_-$.
Adding the bounds for $D_+$ and $D_-$, we obtain \eqref{eq:bad}.
\end{proof}

The next lemma bounds the number of homomorphisms of a fixed graph into prescribed vertex subsets.
Let $Q$ be a fixed graph.
To each $i\in V(Q)$, we assign a nonempty set $D_i\subseteq V(G)$, which we call the \emph{domain} of $i$.
We denote by $t(Q)$ the number of homomorphisms $f:Q\to G$ with $f(i)\in D_i$ for all $i$.

\begin{lem}\label{lem:count}
If $\beta\le p^{\frac{d_Q(i)+d_Q(j)}2}\sqrt{|D_i||D_j|}$ for every edge $ij\in E(Q)$, then
\begin{equation}\label{eq:count}
 t(Q)\le 2^{e(Q)}p^{e(Q)}\prod_i |D_i|.
\end{equation}
In particular, \eqref{eq:count} holds if $\Delta(Q)\le h$ and $\beta\le p^h\min_i|D_i|$.
\end{lem}

\begin{proof}
The proof is by induction on $e(Q)$.
If $e(Q)=0$, then \eqref{eq:count} holds with equality.
Now suppose that $e(Q)\ge1$ and fix an edge $ij\in E(Q)$.
We write $Q-ij$ for the graph obtained from $Q$ by deleting the edge $ij$, and $Q-\{i,j\}$ for the graph obtained by deleting the vertices $i$ and $j$.
The remaining vertices keep their domains.
Since degrees do not increase when edges or vertices are deleted, both graphs satisfy the assumption of the lemma.

Let $\Phi$ be the set of homomorphisms $f:Q-\{i,j\}\to G$ with $f(k)\in D_k$ for all $k\in V(Q)\setminus\{i,j\}$.
For $f\in\Phi$, define
\[
 U_f=D_i\cap\bigcap_{k\in N_Q(i)\setminus\{j\}}N_G(f(k)),\qquad
 W_f=D_j\cap\bigcap_{k\in N_Q(j)\setminus\{i\}}N_G(f(k)),
\]
where an empty intersection is $V(G)$.
In other words, $U_f$ consists of the vertices of $D_i$ that are adjacent to the images of all neighbors of $i$ other than $j$.
Similarly, $W_f$ consists of the vertices of $D_j$ that are adjacent to the images of all neighbors of $j$ other than $i$.
Here the edge $ij$ is ignored.
Given $x\in D_i$ and $y\in D_j$, we extend $f$ by mapping $i$ to $x$ and $j$ to $y$.
The extended map is a homomorphism of $Q-ij$ if and only if $x\in U_f$ and $y\in W_f$.
It is a homomorphism of $Q$ if and only if, in addition, $xy\in E(G)$.
Summing over all $f\in\Phi$, we obtain
\[
 t(Q-\{i,j\})=\sum_{f\in\Phi}1,\qquad
 t(Q-ij)=\sum_{f\in\Phi}|U_f||W_f|,\qquad
 t(Q)=\sum_{f\in\Phi}e_G(U_f,W_f).
\]
By bijumbledness, $e_G(U_f,W_f)\le p|U_f||W_f|+\beta\sqrt{|U_f||W_f|}$ for every $f\in\Phi$.
Moreover, the Cauchy--Schwarz inequality gives
\[
 \sum_{f\in\Phi}\sqrt{|U_f||W_f|}\le\Bigl(\sum_{f\in\Phi}1\Bigr)^{\frac12}\Bigl(\sum_{f\in\Phi}|U_f||W_f|\Bigr)^{\frac12}
 =\sqrt{t(Q-\{i,j\})\,t(Q-ij)}.
\]
Therefore,
\begin{equation}\label{eq:count-step}
 t(Q)\le p\,t(Q-ij)+\beta\sqrt{t(Q-\{i,j\})\,t(Q-ij)} .
\end{equation}

We now bound the right-hand side of \eqref{eq:count-step}.
Write $\Pi=\prod_{k\in V(Q)}|D_k|$ and $\sigma=d_Q(i)+d_Q(j)$.
The graph $Q-ij$ has $e(Q)-1$ edges, and the induction hypothesis gives $t(Q-ij)\le2^{e(Q)-1}p^{e(Q)-1}\Pi$.
Similarly, the graph $Q-\{i,j\}$ has $e(Q)-\sigma+1$ edges, and we have
\[
 t(Q-\{i,j\})\le2^{e(Q)-\sigma+1}p^{e(Q)-\sigma+1}\frac{\Pi}{|D_i||D_j|}.
\]
It follows that
\[
 \beta\sqrt{t(Q-\{i,j\})\,t(Q-ij)}\le2^{e(Q)-\frac\sigma2}p^{e(Q)}\Pi\cdot\frac{\beta}{p^{\frac\sigma2}\sqrt{|D_i||D_j|}}
 \le2^{e(Q)-\frac\sigma2}p^{e(Q)}\Pi\le\frac12\cdot2^{e(Q)}p^{e(Q)}\Pi,
\]
where the second inequality holds by the assumption of the lemma for the edge $ij$, and the last holds as $\sigma\ge2$.
Together with \eqref{eq:count-step} and $p\,t(Q-ij)\le\frac12\cdot2^{e(Q)}p^{e(Q)}\Pi$, this proves \eqref{eq:count}.
This completes the induction.
\end{proof}

We now turn to the main estimate of this section.
A \emph{subprobability measure} on a finite set $\Omega$ is a function $\mu:\Omega\to[0,1]$ with $\sum_{x\in\Omega}\mu(x)\le1$.
For a function $X$ on $\Omega$ whose values are real numbers, vectors or matrices, we write $\E_\mu X=\sum_{x\in\Omega}\mu(x)X(x)$.
If $\sum_{x\in\Omega}\mu(x)=1$, then $\mu$ is a probability measure and $\E_\mu X$ is the usual expectation of $X$.
The column of a matrix $M$ indexed by $x$ is denoted by $M_{\bullet x}$.
Let $H$ be a graph on $[r]$ with $1\le r\le\Delta$, and write $e=e(H)$.
For $x=(x_1,\ldots,x_r)\in V(G)^r$, define $z(x)=\one_{\CN(\{x_1,\ldots,x_r\})}-p^r\one$.

\begin{lem}\label{lem:moment}
Let $K_0>0$, and let $\mu$ be a subprobability measure on $V(G)^r$ such that
\[
 \mu(x)\le K_0p^{-e}n^{-r}\prod_{ij\in E(H)} A_{x_ix_j}
\]
for every $x\in V(G)^r$.
Then
\begin{equation}\label{eq:moment-all}
 \E_\mu zz^\top\preceq2^{\Delta^2}K_0\frac{\Lambda^2}{n}I_n.
\end{equation}
If $H$ contains a non-edge, then
\begin{equation}\label{eq:moment-nonedge}
 \E_\mu zz^\top\preceq2^{\Delta^2}K_0p\frac{\Lambda^2}{n}I_n.
\end{equation}
\end{lem}

\begin{proof}
Fix a unit vector $u$ indexed by $V(G)$.
Note that $u^\top(\E_\mu zz^\top)u=\E_\mu\langle u,z\rangle^2$.
Hence it suffices to bound $\E_\mu\langle u,z\rangle^2$ for every such $u$.
Recall that $B=A-pJ$, and so $B_{\bullet w}=A_{\bullet w}-p\one$ for every $w\in V(G)$.

Suppose first that $r=1$.
Then $H$ has no non-edges, and only \eqref{eq:moment-all} has to be proved.
We have $z(x)=\one_{N(x)}-p\one=B_{\bullet x}$ and $\mu(x)\le K_0/n$ for every $x\in V(G)$.
Therefore,
\[
 \E_\mu\langle u,z\rangle^2\le\frac{K_0}{n}\sum_{x\in V(G)}\langle u,B_{\bullet x}\rangle^2
 =\frac{K_0}{n}\|B^\top u\|^2\le K_0\frac{\Lambda^2}{n}\le2^{\Delta^2}K_0\frac{\Lambda^2}{n}.
\]
This proves \eqref{eq:moment-all} for $r=1$.

Now suppose that $r\ge2$.
In the following, products of vectors are taken coordinatewise.
For $i\in[r]$, let $D_i(x)$ be the diagonal matrix with diagonal $\prod_{j>i}A_{\bullet x_j}$, and define
\[
 R_i=\E_\mu\langle u,D_i(x)B_{\bullet x_i}\rangle^2.
\]
For $v\in V(G)$, we denote by $t_i(v)$ the number of homomorphisms from $H-i$ to $G$ that map every vertex $j>i$ into $N(v)$.

\begin{claim}\label{cl:decomposition}
We have $\E_\mu\langle u,z\rangle^2\le r\sum_{i=1}^rp^{2i-2}R_i$.
\end{claim}

\begin{proof}[Proof of Claim~\ref{cl:decomposition}]
For $0\le i\le r$, define $y_i(x)=p^i\prod_{j>i}A_{\bullet x_j}$.
Then $y_0(x)=\one_{\CN(\{x_1,\ldots,x_r\})}$ and $y_r(x)=p^r\one$.
Moreover, for every $i\in[r]$,
\[
 y_{i-1}(x)-y_i(x)=p^{i-1}(A_{\bullet x_i}-p\one)\prod_{j>i}A_{\bullet x_j}=p^{i-1}D_i(x)B_{\bullet x_i}.
\]
Summing over $i$, we obtain
\[
 z(x)=y_0(x)-y_r(x)=\sum_{i=1}^rp^{i-1}D_i(x)B_{\bullet x_i}.
\]
By the Cauchy--Schwarz inequality, it follows that
\[
 \E_\mu\langle u,z\rangle^2=\E_\mu\Bigl(\sum_{i=1}^rp^{i-1}\langle u,D_i(x)B_{\bullet x_i}\rangle\Bigr)^2
 \le r\sum_{i=1}^rp^{2i-2}\,\E_\mu\langle u,D_i(x)B_{\bullet x_i}\rangle^2=r\sum_{i=1}^rp^{2i-2}R_i.
\]
This proves Claim~\ref{cl:decomposition}.
\end{proof}

\begin{claim}\label{cl:sum-out}
For every $i\in[r]$, we have
\[
 R_i\le\frac{K_0\Lambda^2}{p^en^r}\sum_{v\in V(G)}u_v^2\,t_i(v).
\]
\end{claim}

\begin{proof}[Proof of Claim~\ref{cl:sum-out}]
Let $x_{-i}$ be the tuple of all coordinates of $x$ other than $x_i$, and define $a_i(x_{-i})=\prod_{jk\in E(H-i)}A_{x_jx_k}$.
Since all entries of $A$ are $0$ or $1$, omitting the factors $A_{x_ix_j}$ from the assumption on $\mu$ gives $\mu(x)\le K_0p^{-e}n^{-r}a_i(x_{-i})$.
The matrix $D_i=D_i(x)$ does not depend on $x_i$ either.
For fixed $x_{-i}$, we have
\[
 \sum_{x_i\in V(G)}\langle u,D_iB_{\bullet x_i}\rangle^2
 =\sum_{x_i\in V(G)}\langle D_iu,B_{\bullet x_i}\rangle^2
 =\|B^\top D_iu\|^2\le\Lambda^2\|D_iu\|^2
 =\Lambda^2\sum_{v\in V(G)}u_v^2\prod_{j>i}A_{vx_j},
\]
where the last equality holds as the diagonal entries of $D_i$ are $0$ or $1$.
Note that $a_i(x_{-i})\prod_{j>i}A_{vx_j}$ is $1$ if the map $j\mapsto x_j$ is one of the homomorphisms counted by $t_i(v)$, and it is $0$ otherwise.
Hence $\sum_{x_{-i}}a_i(x_{-i})\prod_{j>i}A_{vx_j}=t_i(v)$ for every $v\in V(G)$.
Therefore,
\begin{align*}
 R_i&\le\frac{K_0}{p^en^r}\sum_{x_{-i}}a_i(x_{-i})\sum_{x_i\in V(G)}\langle u,D_iB_{\bullet x_i}\rangle^2\\
 &\le\frac{K_0\Lambda^2}{p^en^r}\sum_{v\in V(G)}u_v^2\sum_{x_{-i}}a_i(x_{-i})\prod_{j>i}A_{vx_j}
 =\frac{K_0\Lambda^2}{p^en^r}\sum_{v\in V(G)}u_v^2\,t_i(v).
\end{align*}
This proves Claim~\ref{cl:sum-out}.
\end{proof}

\begin{claim}\label{cl:hom-bound}
For every $i\in[r]$ and every $v\in V(G)$, we have
\[
 t_i(v)\le2^{\frac{r(r-1)}2}p^{e-d_H(i)+r-i}n^{r-1}.
\]
\end{claim}

\begin{proof}[Proof of Claim~\ref{cl:hom-bound}]
We apply Lemma~\ref{lem:count} to $Q=H-i$, where the vertices $j>i$ have domain $N(v)$ and the vertices $j<i$ have domain $V(G)$.
The graph $H-i$ has $r-1$ vertices, and so its maximum degree is at most $r-2$.
By Lemma~\ref{lem:host-deg}, we have $apn/2\le|N(v)|\le2pn$, and so every domain has size at least $apn/2$.
Moreover,
\[
 \beta\le\eps p^\Delta n\le\frac a2p^{r-1}n=p^{r-2}\cdot\frac{apn}2,
\]
where the second inequality holds as $\eps\le a/4$ and $r\le\Delta$.
So the assumption of Lemma~\ref{lem:count} is satisfied with $h=r-2$.
Note that $H-i$ has $e-d_H(i)\le(r-1)(r-2)/2$ edges.
Together with $r-i\le r-1$, this gives $e-d_H(i)+r-i\le r(r-1)/2$.
Then \eqref{eq:count} gives
\begin{align*}
 t_i(v)&\le2^{e-d_H(i)}p^{e-d_H(i)}(2pn)^{r-i}n^{i-1}\\
 &=2^{e-d_H(i)+r-i}p^{e-d_H(i)+r-i}n^{r-1}
 \le2^{\frac{r(r-1)}2}p^{e-d_H(i)+r-i}n^{r-1}.
\end{align*}
This proves Claim~\ref{cl:hom-bound}.
\end{proof}

Recall that $\sum_vu_v^2=1$.
By Claims~\ref{cl:sum-out} and~\ref{cl:hom-bound}, we have
\[
 R_i\le\frac{K_0\Lambda^2}{p^en^r}\cdot2^{\frac{r(r-1)}2}p^{e-d_H(i)+r-i}n^{r-1}
 =2^{\frac{r(r-1)}2}K_0\frac{\Lambda^2}{n}p^{r-i-d_H(i)}
\]
for every $i\in[r]$.
Together with Claim~\ref{cl:decomposition}, this implies that
\begin{equation}\label{eq:moment-sum}
 \E_\mu\langle u,z\rangle^2\le r2^{\frac{r(r-1)}2}K_0\frac{\Lambda^2}{n}\sum_{i=1}^rp^{s_i},
\end{equation}
where $s_i=r+i-2-d_H(i)$.
Since $d_H(i)\le r-1$, we have $s_i\ge i-1\ge0$ for every $i\in[r]$, and so $\sum_{i=1}^rp^{s_i}\le r$.
By \eqref{eq:moment-sum}, we obtain
\[
 \E_\mu\langle u,z\rangle^2\le r^22^{\frac{r(r-1)}2}K_0\frac{\Lambda^2}{n}\le2^{\Delta^2}K_0\frac{\Lambda^2}{n},
\]
where the last inequality holds as $r^2\le2^{r(r+1)/2}$ and $r\le\Delta$.
As $u$ is an arbitrary unit vector, this proves \eqref{eq:moment-all}.

Suppose now that $H$ contains a non-edge.
Permuting the labels of the vertices of $H$ and the coordinates of $x$ in the same way changes neither the assumption on $\mu$ nor the vector $z(x)$.
Hence we may assume that the vertex $1$ is an endpoint of a non-edge.
Then $d_H(1)\le r-2$, and so $s_1\ge1$.
Together with $s_i\ge i-1\ge1$ for $i\ge2$, this gives $\sum_{i=1}^rp^{s_i}\le rp$.
Using \eqref{eq:moment-sum} again, we obtain
\[
 \E_\mu\langle u,z\rangle^2\le r^22^{\frac{r(r-1)}2}K_0p\frac{\Lambda^2}{n}\le2^{\Delta^2}K_0p\frac{\Lambda^2}{n}.
\]
This holds for every unit vector $u$, which proves \eqref{eq:moment-nonedge}.
\end{proof}

We also need a lemma on matchings in bipartite graphs, where each vertex on one side may only be matched to a vertex in a short random list of its neighbors.
The setup is as follows.
Fix $0<a_0,\gamma\le1$ and $d\ge0$, and define
\begin{equation}\label{eq:listconst}
 \omega=\Bigl(\frac{a_0\gamma}{6}\Bigr)^{2d+1},\qquad
 \eta=\frac{\gamma\sqrt\omega}{2},\qquad
 \ell=\Bigl\lceil\frac{12}{\gamma\omega}\Bigr\rceil.
\end{equation}
Let $0<p\le1$, and let $\Gamma$ be a bipartite graph with bipartition $(X,Y)$, where $|X|=m$, $|Y|=M\le n$ and $M-m\ge\gamma n$.
We write $d_x=|N_\Gamma(x)|$ for the degree of a vertex $x\in X$ in $\Gamma$.
Suppose that $d_x\ge a_0p^dn$ for every $x\in X$.
The \emph{row-normalized biadjacency matrix} $P$ of $\Gamma$ has rows indexed by $X$ and columns indexed by $Y$, where $P_{xy}=1/d_x$ if $xy\in E(\Gamma)$, and $P_{xy}=0$ otherwise.
Suppose that $\|P-J/M\|\le\eta\sqrt p$, where $J$ is the $m\times M$ all-ones matrix.
Fix $0\le\tau\le\min\{1/4,\gamma/4\}$.
For each $x\in X$, delete at most $\tau d_x$ of the edges incident with $x$, and denote by $N'(x)$ the set of the remaining neighbors of $x$.
Then, independently for each $x\in X$, take a uniformly random ordering of $N'(x)$.
The list $L(x)$ consists of the first $\ell$ vertices in this ordering if $|N'(x)|\ge\ell$, and $L(x)=N'(x)$ otherwise.
Let $\Gamma_L$ be the bipartite graph with bipartition $(X,Y)$ in which every $x\in X$ is adjacent to exactly the vertices of $L(x)$.
A matching is \emph{$X$-saturating} if it covers every vertex of $X$.

\begin{lem}\label{lem:list}
In this setup, with probability at least $\frac12$, the graph $\Gamma_L$ contains an $X$-saturating matching.
\end{lem}

\begin{proof}
For $S\subseteq X$ and $D\subseteq Y$, we denote by $\mathcal A(S,D)$ the event that $L(x)\subseteq D$ for every $x\in S$.
Suppose that $\Gamma_L$ contains no $X$-saturating matching.
By Hall's theorem, there is a nonempty set $S\subseteq X$ with $\bigl|\bigcup_{x\in S}L(x)\bigr|\le|S|-1$.
Note that $|N'(x)|\ge(1-\tau)d_x\ge\frac34d_x>0$ for every $x\in X$.
Thus the sets $L(x)$ are nonempty, and so $|S|\ge2$.
Moreover, $|S|\le m<M$, and hence some set $D\subseteq Y$ of size $|S|-1$ contains $\bigcup_{x\in S}L(x)$.
Then $\mathcal A(S,D)$ occurs.
Therefore, the probability that $\Gamma_L$ contains no $X$-saturating matching is at most $\sum_{s=2}^m\alpha_s$, where
\[
 \alpha_s=\sum_{|S|=s,\,|D|=s-1}\PP(\mathcal A(S,D))
\]
and the sum is over all $S\subseteq X$ with $|S|=s$ and all $D\subseteq Y$ with $|D|=s-1$.
It suffices to prove that $\sum_{s=2}^m\alpha_s\le1/2$.
Now fix $2\le s\le m$, $S\subseteq X$ with $|S|=s$ and $D\subseteq Y$ with $|D|=s-1$.
For $x\in S$, define $f_x=|N'(x)\cap D|/|N'(x)|$, and write $\bar f=s^{-1}\sum_{x\in S}f_x$ for the average of these numbers.

\begin{claim}\label{cl:list-event}
We have $\PP(\mathcal A(S,D))\le\bar f^{\,\ell s}$.
\end{claim}

\begin{proof}[Proof of Claim~\ref{cl:list-event}]
Fix $x\in S$, and write $k=|N'(x)|$ and $k'=|N'(x)\cap D|$.
If $k<\ell$, then $L(x)=N'(x)$, and so $\PP(L(x)\subseteq D)$ is $1$ if $f_x=1$, and it is $0$ otherwise.
If $k\ge\ell$, then the vertices of $L(x)$ are chosen from $N'(x)$ one after another without replacement, and we obtain
\[
 \PP(L(x)\subseteq D)=\prod_{i=0}^{\ell-1}\frac{\max\{k'-i,0\}}{k-i}\le\Bigl(\frac{k'}k\Bigr)^\ell=f_x^\ell,
\]
where the inequality holds as $k'\le k$.
Thus $\PP(L(x)\subseteq D)\le f_x^\ell$ in both cases.
The orderings for distinct vertices of $X$ are independent.
By the AM-GM inequality, it follows that
\[
 \PP(\mathcal A(S,D))=\prod_{x\in S}\PP(L(x)\subseteq D)\le\Bigl(\prod_{x\in S}f_x\Bigr)^\ell\le\bar f^{\,\ell s}.
\]
This proves Claim~\ref{cl:list-event}.
\end{proof}

\begin{claim}\label{cl:list-small}
We have $\bar f\le\frac12\bigl(\frac{s}{\omega n}\bigr)^{\frac1{2d+1}}$.
\end{claim}

\begin{proof}[Proof of Claim~\ref{cl:list-small}]
For every $x\in S$, the bound $|N'(x)|\ge\frac34d_x$ gives $f_x\le\frac43|N_\Gamma(x)\cap D|/d_x$.
By the definition of $P$, we have $\sum_{x\in S}|N_\Gamma(x)\cap D|/d_x=\one_S^\top P\one_D$.
Averaging over $x\in S$ and using $\|P-J/M\|\le\eta\sqrt p$ and $|D|\le|S|=s$, we obtain
\begin{equation}\label{eq:list-norm}
 \bar f\le\frac4{3s}\one_S^\top P\one_D\le\frac4{3s}\Bigl(\frac{|S||D|}M+\eta\sqrt{p|S||D|}\Bigr)\le\frac43\Bigl(\frac sM+\eta\sqrt p\Bigr).
\end{equation}
Moreover, the bounds $|N_\Gamma(x)\cap D|\le s$ and $d_x\ge a_0p^dn$ for $x\in S$ imply that
\begin{equation}\label{eq:list-degree}
 \bar f\le\frac{4s}{3a_0p^dn}.
\end{equation}
Set $z=s/n$ and $b=1/(2d+1)$, so that $0<z\le1$ and $1-2bd=b$.
If $p\ge z^{2b}$, then $z/p^d\le z^{1-2bd}=z^b$, and \eqref{eq:list-degree} gives $\bar f\le4z^b/(3a_0)$.
If $p<z^{2b}$, then \eqref{eq:list-norm} gives $\bar f\le\frac43(z/\gamma+z^b)\le8z^b/(3\gamma)$, where we use $M\ge\gamma n$, $\eta\le1$ and $z\le z^b$.
In both cases, $\bar f\le3z^b/(a_0\gamma)$.
Recall that $\omega^b=a_0\gamma/6$.
Hence
\[
 \bar f\le\frac{3z^b}{a_0\gamma}=\frac12\Bigl(\frac z\omega\Bigr)^b=\frac12\Bigl(\frac{s}{\omega n}\Bigr)^{\frac1{2d+1}}.
\]
This proves Claim~\ref{cl:list-small}.
\end{proof}

\begin{claim}\label{cl:list-large}
If $s\ge\omega n$, then $\bar f\le1-\frac\gamma4$.
\end{claim}

\begin{proof}[Proof of Claim~\ref{cl:list-large}]
Write $\overline D=Y\setminus D$.
At most $\tau d_x$ edges at each $x\in S$ are deleted, and so
\[
 1-f_x=\frac{|N'(x)\cap\overline D|}{|N'(x)|}\ge\frac{|N_\Gamma(x)\cap\overline D|-\tau d_x}{d_x}=\frac{|N_\Gamma(x)\cap\overline D|}{d_x}-\tau.
\]
Averaging over $x\in S$, we obtain $1-\bar f\ge s^{-1}\one_S^\top P\one_{\overline D}-\tau$.
Note that $\gamma n\le M-m\le|\overline D|\le n$.
Together with $\|P-J/M\|\le\eta$, $s\ge\omega n$ and $\tau\le\gamma/4$, this gives
\[
 \bar f\le1-\frac{|\overline D|}M+\eta\sqrt{\frac{|\overline D|}s}+\tau\le1-\gamma+\frac\eta{\sqrt\omega}+\frac\gamma4=1-\frac\gamma4,
\]
where the last equality holds as $\eta=\gamma\sqrt\omega/2$.
This proves Claim~\ref{cl:list-large}.
\end{proof}

We now bound $\alpha_s$.
Suppose first that $s\le\omega n$.
By Claims~\ref{cl:list-event} and~\ref{cl:list-small}, we have
\[
 \PP(\mathcal A(S,D))\le2^{-\ell s}\Bigl(\frac{s}{\omega n}\Bigr)^{\frac{\ell s}{2d+1}}\le2^{-\ell s}\Bigl(\frac{s}{\omega n}\Bigr)^{2s},
\]
where the last inequality holds as $s\le\omega n$ and $\ell\ge12/\omega\ge12\cdot6^{2d+1}\ge2(2d+1)$.
The number of choices for $S$ and $D$ is at most $\binom ns\binom n{s-1}\le(en/s)^s(en/(s-1))^{s-1}\le(2en/s)^{2s}$, where the last inequality holds as $s/2\le s-1<n$.
Therefore,
\[
 \alpha_s\le\Bigl(\frac{2en}s\Bigr)^{2s}2^{-\ell s}\Bigl(\frac{s}{\omega n}\Bigr)^{2s}=\Bigl(\frac{4e^2}{2^\ell\omega^2}\Bigr)^s\le16^{-s},
\]
where the last inequality holds as $2^\ell\ge2^{12/\omega}\ge512\omega^{-2}$ and $4e^2\le32$.
Summing over $s$, we obtain $\sum_{2\le s\le\omega n}\alpha_s\le\sum_{s\ge2}16^{-s}<1/4$.

Suppose now that $s>\omega n$.
By Claims~\ref{cl:list-event} and~\ref{cl:list-large}, we have $\PP(\mathcal A(S,D))\le(1-\gamma/4)^{\ell s}\le e^{-\gamma\ell\omega n/4}\le e^{-3n}$, where the last inequality holds as $\ell\ge12/(\gamma\omega)$.
Clearly, there are at most $2^m2^M\le4^n$ choices for $S$ and $D$ over all $s$.
Hence $\sum_{\omega n<s\le m}\alpha_s\le4^ne^{-3n}<1/4$.
Adding the two sums, we conclude that $\sum_{s=2}^m\alpha_s\le1/2$.
This completes the proof.
\end{proof}

The next lemma is used to verify the assumption $\|P-J/M\|\le\eta\sqrt p$ of Lemma~\ref{lem:list}.
Let $\Gamma$ be a bipartite graph with bipartition $(X,Y)$ and $|Y|=M$ in which every $x\in X$ has degree $d_x>0$, and let $P$ be its row-normalized biadjacency matrix.
Fix $\rho>0$ and weights $w_x>0$ with $w_xd_x\ge\rho$ for every $x\in X$.
We write $W$ for the matrix obtained from the biadjacency matrix of $\Gamma$ by multiplying each row $x\in X$ by $w_x$, and $J$ for the all-ones matrix of the same size.

\begin{lem}\label{lem:projection}
For every real number $q_0$, we have
\[
 \Bigl\|P-\frac JM\Bigr\|\le\frac1\rho\|W-q_0J\|.
\]
\end{lem}

\begin{proof}
Fix a real number $q_0$, and denote by $J_M$ the $M\times M$ all-ones matrix.
Every row of $P$ sums to one, and so $PJ_M=J$.
Together with $P=\diag((w_xd_x)^{-1})W$, this gives
\[
 P-\frac JM=P\Bigl(I_M-\frac{J_M}M\Bigr)=\diag((w_xd_x)^{-1})W\Bigl(I_M-\frac{J_M}M\Bigr).
\]
Note that $JJ_M=MJ$, and so $q_0J(I_M-J_M/M)=0$.
Hence we may replace $W$ by $W-q_0J$ on the right-hand side, and we obtain
\[
 P-\frac JM=\diag((w_xd_x)^{-1})(W-q_0J)\Bigl(I_M-\frac{J_M}M\Bigr).
\]
The matrix $I_M-J_M/M$ is an orthogonal projection, and hence its norm is at most $1$.
The norm of $\diag((w_xd_x)^{-1})$ is at most $1/\rho$.
This proves the lemma.
\end{proof}

\section{Target graphs without clique components}\label{sec:boundary}

In this section, we consider target graphs that have no $K_{\Delta+1}$ component.
The following proposition provides a reserved core $\mathcal C$ in the host graph such that the target graph can be embedded into every vertex set of the right size containing $\mathcal C$.
Recall that $L_G=\{v\in V(G):d_G(v)\le2pn\}$.

\begin{prop}\label{prop:core}
For every $a>0$ and every integer $\Delta\ge2$, there exist $\eps_0>0$ and $n_0$ such that the following holds for all $n\ge n_0$.
Let $G$ be an $n$-vertex $(p,\beta)$-bijumbled graph with $0<p\le1$, $\delta(G)\ge apn$ and $\beta\le\eps_0p^\Delta n$.
Let $F$ be an $N$-vertex graph with $\frac n2\le N\le n$, $\Delta(F)\le\Delta$ and no $K_{\Delta+1}$ component.
Then there exists a set $\mathcal C\subseteq L_G$ with $|\mathcal C|\le N-\frac{n}{8(\Delta+1)}$ such that $G[V']$ contains a copy of $F$ for every $N$-vertex set $V'\supseteq\mathcal C$.
Moreover, with probability $1-o(1)$, a uniformly random $N$-vertex subset $S$ of $V(G)$ contains such a set $\mathcal C=\mathcal C(S)$.
\end{prop}

The rest of this section is devoted to the proof of Proposition~\ref{prop:core}.
From now on, $F$ is a target graph as in Proposition~\ref{prop:core}, and $G$ is the host graph with bounded degrees constructed in Section~\ref{sec:moment}.
Recall that $G$ is a spanning subgraph of the original host graph.
Thus every copy of $F$ in $G$ is also a copy in the original host graph.
As in Section~\ref{sec:moment}, the discrepancy bound of $G$ is $\beta=5\beta_{\mathrm{orig}}$.

Set $t=\Delta^2+1$.
Let $\eta$ and $\ell$ be the constants in \eqref{eq:listconst} for $a_0=1/(100\Delta^3)$, $\gamma=1/(20\Delta^3)$ and $d=\Delta-1$.
We prove Proposition~\ref{prop:core} with $\eps_0=\eps/5$, where
\[
 K=(210\Delta^3\ell)^{2\Delta^{2\Delta^2+5}},\qquad
 \zeta=ae^{-3K},\qquad
 \eps=\zeta^{2\Delta+4}.
\]
Then $\beta\le5\eps_0p^\Delta n=\eps p^\Delta n$.
Note that $K\ge12000\cdot2^\Delta\Delta^3\ell$ and $\zeta\le e^{-3K}\le K^{-2}$.
By the definition of $\kappa$ and the inequality $1+\log(1/\eps)\le2/\sqrt\eps$, we have
\begin{equation}\label{eq:kappa}
 \kappa\le20(\Delta+1)\sqrt\eps=20(\Delta+1)\zeta^{\Delta+2}\le\frac{\zeta^{\Delta+1}}{200\Delta^3\ell K}.
\end{equation}
Similarly,
\begin{equation}\label{eq:epssmall}
 \eps\le\sqrt\eps=\zeta^{\Delta+2}\le\frac{\zeta}{12000\cdot2^\Delta\Delta^3}.
\end{equation}
In particular, $\eps\le a/4$, and so the results of Section~\ref{sec:moment} apply.
Throughout this section, we assume that $n$ is sufficiently large in terms of $a$ and $\Delta$.

Fix a maximal independent set $T$ in $F$.
By the maximality of $T$, every vertex of $F$ outside $T$ has a neighbor in $T$, and so
\[
 V(F)=\bigcup_{y\in T}\bigl(\{y\}\cup N_F(y)\bigr).
\]
It follows that
\[
 N=|V(F)|\le\sum_{y\in T}\bigl(1+d_F(y)\bigr)\le(\Delta+1)|T|.
\]
Together with $N\ge n/2$, this gives
\[
 |T|\ge\frac{N}{\Delta+1}\ge\frac{n}{2(\Delta+1)}\ge\frac{n}{3\Delta},
\]
where the last inequality holds as $\Delta\ge2$.
For every $y\in V(F)$, there are at most $1+\Delta+\Delta^2+\Delta^3+\Delta^4\le2\Delta^4$ vertices at distance at most four from $y$ in $F$, including $y$ itself.
Together with $|T|\ge n/(3\Delta)$, this shows that we can greedily choose a set $I\subseteq T$ of size $m=\lfloor n/(6\Delta^5)\rfloor$ whose vertices are pairwise at distance at least five in $F$.
For $y\in I$, the graph $P_y=F[N_F(y)]$, with its vertices labeled, is called the \emph{block} with center $y$.
The set $B_0=\bigcup_{y\in I}N_F(y)$ is called the \emph{boundary}.
The blocks have the following properties.
\begin{itemize}
 \item The blocks are pairwise disjoint, and there are no edges between distinct blocks.
 \item For every $v\in V(F)$, the set $N_F(v)\cap B_0$ is contained in a single block. Otherwise, two neighbors of $v$ in different blocks would yield a walk of length at most four between the centers of these blocks.
 \item Every block on $\Delta$ vertices contains a non-edge. Otherwise, the block and its center would form a $K_{\Delta+1}$ component of $F$.
\end{itemize}

Define $F^2$ to be the graph on the same vertex set as $F$ in which two distinct vertices are adjacent if and only if their distance in $F$ is at most two.
Let $X_1,\ldots,X_t$ be the color classes of a proper coloring of $F^2[V(F)\setminus(T\cup B_0)]$.
Such a coloring exists, since $F^2$ has maximum degree at most $\Delta^2=t-1$.
Thus distinct vertices of one class are at distance at least three in $F$.
For $x\in X_j$, define
\[
 Q_x=N_F(x)\cap(B_0\cup X_1\cup\cdots\cup X_{j-1}),
 \qquad k_x=|Q_x|\le\Delta-1.
\]
The upper bound on $k_x$ holds because $x$ has a neighbor in $T$.
In the following, we embed $F$ into $G$ in several steps.
We first embed the boundary $B_0$, then the classes $X_1,\ldots,X_t$ one after another in this order, and finally the set $T$.
With this choice of the order, $Q_x$ is the set of neighbors of $x$ that are embedded before $x$.
Set $s=\lceil n/(20\Delta^3)\rceil$.
Then $(t+1)s\le|T|/4$, as $t+1\le3\Delta^2/2$ and $|T|\ge n/(3\Delta)$.
Let $S$ be a uniformly random $N$-vertex subset of $V(G)$.

\begin{lem}\label{lem:pools}
With probability $1-o(1)$, there exist pairwise disjoint sets $Z_0,\ldots,Z_t,R\subseteq S\cap L$ with the following properties.
\begin{enumerate}
 \item[(i)] $|Z_0|=|B_0|+s$, $|R|=\bigl\lfloor\frac{|T|}2\bigr\rfloor$ and $|Z_j|=|X_j|+s$ for every $j\in[t]$.
 \item[(ii)] For every $U\in\{R,Z_0,\ldots,Z_t\}$ and every $D\subseteq V(G)$ with $|D|\le\Delta$ and $|\CN(D)|\ge\frac a4qn$, we have
 \begin{equation}\label{eq:pool}
  |\CN(D)\cap U|\ge\frac{|\CN(D)|}{80\Delta^3}.
 \end{equation}
\end{enumerate}
In particular, $|N(v)\cap Z_0|\ge\frac{apn}{160\Delta^3}$ for every $v\in V(G)$.
\end{lem}

\begin{proof}
The sets $T,B_0,X_1,\ldots,X_t$ form a partition of $V(F)$, and so $|B_0|+\sum_{j=1}^t|X_j|=N-|T|$.
If $Z_0,\ldots,Z_t,R$ are pairwise disjoint sets with the sizes in (i) and $\mathcal C=Z_0\cup\cdots\cup Z_t\cup R$ is their union, then
\[
 |\mathcal C|=|Z_0|+\sum_{j=1}^t|Z_j|+|R|=N-|T|+(t+1)s+\Bigl\lfloor\frac{|T|}2\Bigr\rfloor\le N-\frac{|T|}4,
\]
where the inequality holds as $(t+1)s\le|T|/4$.
By \eqref{eq:exception}, we have $|\oL|\le\eps^2qn$.
Then \eqref{eq:epssmall} gives $|S\cap L|\ge N-|\oL|\ge N-|T|/4\ge|\mathcal C|$.
So we can choose $Z_0,\ldots,Z_t,R$ uniformly at random as pairwise disjoint subsets of $S\cap L$ with the sizes in (i).
Conditional on $|S\cap L|$, each of these sets is a uniform subset of $L$ of size at least $n/(20\Delta^3)$.

Now fix $U$ and $D$ as in (ii).
Recall that $|\oL|\le\eps^2qn\le\frac a8qn$.
Together with $|\CN(D)|\ge\frac a4qn$, this gives
\[
 |\CN(D)\cap L|\ge|\CN(D)|-|\oL|\ge|\CN(D)|-\frac a8qn\ge\frac{|\CN(D)|}2.
\]
Hence
\[
 \E|\CN(D)\cap U|=\frac{|\CN(D)\cap L||U|}{|L|}\ge\frac{|\CN(D)|}{40\Delta^3},
\]
where the inequality holds as $|U|\ge n/(20\Delta^3)$ and $|L|\le n$.
Applying Lemma~\ref{lem:hyper} with $\rho=\frac12\E|\CN(D)\cap U|$, we obtain
\[
 \PP\Bigl(|\CN(D)\cap U|<\frac{|\CN(D)|}{80\Delta^3}\Bigr)\le\exp\Bigl(-\frac{\E|\CN(D)\cap U|}8\Bigr)\le\exp\Bigl(-\frac{|\CN(D)|}{320\Delta^3}\Bigr)\le\exp\Bigl(-\frac{aqn}{1280\Delta^3}\Bigr).
\]
There are $t+2=\Delta^2+3$ choices for $U$ and at most $\sum_{i=0}^\Delta\binom ni\le(n+1)^\Delta$ choices for $D$.
Moreover, $qn\ge2^{-\Delta}n^{1/3}$ by \eqref{eq:scales}.
By a union bound, the probability that \eqref{eq:pool} fails for some choice of $U$ and $D$ is at most
\[
 (\Delta^2+3)(n+1)^\Delta\exp\Bigl(-\frac{aqn}{1280\Delta^3}\Bigr)\le(\Delta^2+3)(n+1)^\Delta\exp\Bigl(-\frac{an^{\frac13}}{1280\cdot2^\Delta\Delta^3}\Bigr)=o(1).
\]
Hence (ii) holds with probability $1-o(1)$.
Finally, applying (ii) with $D=\{v\}$ and using $d(v)\ge apn/2$, we obtain $|N(v)\cap Z_0|\ge apn/(160\Delta^3)$.
\end{proof}

Sets $Z_0,\ldots,Z_t,R$ as in Lemma~\ref{lem:pools} are called \emph{pools}.
In the rest of this section, we fix pools $Z_0,\ldots,Z_t,R\subseteq L$ with properties (i) and (ii) in Lemma~\ref{lem:pools}, and write $\mathcal C=Z_0\cup\cdots\cup Z_t\cup R$.
As shown in the proof of Lemma~\ref{lem:pools}, we have $|\mathcal C|\le N-|T|/4$.
The boundary $B_0$ will be embedded into $Z_0$ and each class $X_j$ into $Z_j$, and $R$ is reserved for the final matching.

For $0\le j\le\Delta$, define $\xi_j=j/(20\Delta)$.
A set of $j\le\Delta$ host vertices is \emph{typical} if its common neighborhood in $V(G)$ has size $(1\pm\xi_j)p^j n$.
By \eqref{eq:pool}, a typical set of size $j$ has at least $p^jn/(100\Delta^3)$ common neighbors in every pool.
For a typical set $D\subseteq V(G)$ with $|D|\le\Delta-1$, we denote by $V_D$ the set of all vertices $v\in V(G)\setminus D$ such that $D\cup\{v\}$ is not typical.

\begin{lem}\label{lem:typical}
Let $1\le j\le\Delta$, and let $D\subseteq V(G)$ be a typical $(j-1)$-set.
Then
\begin{equation}\label{eq:exclude}
 |V_D|\le \frac{1000\Delta^2\beta^2}{p^{j+1}n}
 \le 1000\Delta^2\eps^2p^{\Delta-1}n .
\end{equation}
\end{lem}

\begin{proof}
Set $U=\CN(D)$ and $\theta=1/(21\Delta)$.
For $v\in V(G)\setminus D$, we have $|\CN(D\cup\{v\})|=d_G(v,U)$.
Suppose that $\bigl|d_G(v,U)-p|U|\bigr|\le\theta p|U|$.
The set $D$ is typical, and so $\bigl||U|-p^{j-1}n\bigr|\le\xi_{j-1}p^{j-1}n$.
In particular, $|U|\le(1+\xi_{j-1})p^{j-1}n$.
By the triangle inequality, we have
\begin{align*}
 \bigl|d_G(v,U)-p^jn\bigr|&\le\bigl|d_G(v,U)-p|U|\bigr|+p\,\bigl||U|-p^{j-1}n\bigr|\\
 &\le\theta p|U|+\xi_{j-1}p^jn\\
 &\le\bigl(\theta(1+\xi_{j-1})+\xi_{j-1}\bigr)p^jn\\
 &\le\xi_jp^jn,
\end{align*}
where the last inequality holds as $\theta(1+\xi_{j-1})\le1/(20\Delta)=\xi_j-\xi_{j-1}$.
So $D\cup\{v\}$ is typical.
Hence $V_D\subseteq V_\theta(U)$.
Applying \eqref{eq:bad} to $U$ with $\xi=\theta$ and using $|U|\ge\frac{19}{20}p^{j-1}n$, we obtain \eqref{eq:exclude}.
\end{proof}

A labeled copy of $P_y$ is \emph{typical} if the image of every subset of its vertices is typical.
A \emph{boundary packing} is an injective map from $B_0$ to $Z_0$ that maps every block $P_y$ with $y\in I$ to a typical labeled copy of $P_y$.
For $y\in I$, write $r_y=|V(P_y)|$ and $e_y=e(P_y)$.

\begin{lem}\label{lem:tile}
There exists a boundary packing.
Moreover, if $\phi$ is chosen uniformly at random from all boundary packings and $\phi_y$ denotes the restriction of $\phi$ to $V(P_y)$, then the following hold.
\begin{enumerate}
 \item[(i)] For every $y\in I$, every $I'\subseteq I\setminus\{y\}$ and every map $f\colon V(P_y)\to Z_0$, we have
 \[
  \PP\bigl(\phi_y=f\bigm|(\phi_z)_{z\in I'}\bigr)\le(40\Delta^3)^{r_y}p^{-e_y}n^{-r_y}.
 \]
 \item[(ii)] With probability $1-o(1)$, every $v\in V(G)$ satisfies
 \begin{equation}\label{eq:col}
  \sum_{y\in I}p^{\Delta-r_y}\one_{\{\phi(V(P_y))\subseteq N(v)\}}
       \ge \zeta^{\Delta+1}qn.
 \end{equation}
\end{enumerate}
\end{lem}

\begin{proof}
\setcounter{claim}{0}
In the following two claims, $P$ is an arbitrary block with $r$ vertices and $e$ edges.
For a set $Z\subseteq V(G)$, we denote by $t_P(Z)$ the number of typical labeled copies of $P$ with all vertices in $Z$, where $t_P(Z)=1$ if $r=0$.

\begin{claim}\label{cl:tile-lower}
Every $W\subseteq Z_0$ with $|W|\ge s$ satisfies
\[
 t_P(W)\ge(40\Delta^3)^{-r}p^en^r.
\]
Moreover, for every $W\subseteq Z_0$ and every $v\in V(G)$ with $|W\cap N(v)|\ge\zeta pn$, we have
\[
 t_P(W\cap N(v))\ge\Bigl(\frac\zeta2\Bigr)^rp^{e+r}n^r.
\]
\end{claim}

\begin{proof}[Proof of Claim~\ref{cl:tile-lower}]
We may assume that $r\ge1$.
We prove both inequalities together, where $Z$ denotes $W$ or $W\cap N(v)$, respectively.
Order the vertices of $P$ as $u_1,\ldots,u_r$, and denote by $c_i$ the number of neighbors of $u_i$ in $\{u_1,\ldots,u_{i-1}\}$.
If $Z=W$, then we take an arbitrary order, and clearly $c_i\le r-1\le\Delta-1$ for every $i\in[r]$.
If $Z=W\cap N(v)$, then we choose the order such that $c_i\le\Delta-2$ for every $i\in[r]$.
Every order has this property if $r\le\Delta-1$.
If $r=\Delta$, then $P$ contains a non-edge, and we take one of its endpoints as $u_r$.
Write $h=\max_ic_i$.
Note that $|Z|\ge s\ge\zeta n$ if $Z=W$, and that $|Z|\ge\zeta pn$ and $h\le\Delta-2$ if $Z=W\cap N(v)$.
Hence $p^h|Z|\ge\zeta p^{\Delta-1}n$ in both cases.

We choose images $w_1,\ldots,w_r\in Z$ of $u_1,\ldots,u_r$ one after another such that the following two properties hold after each step.
\begin{enumerate}
 \item[(a)] Every set of chosen images is typical.
 \item[(b)] Every set $D$ of $j\le h$ chosen images satisfies $|\CN(D)\cap Z|=(1\pm\xi_j)p^j|Z|$.
\end{enumerate}
Suppose that $w_1,\ldots,w_{i-1}$ have been chosen.
The image $w_i$ has to be a common neighbor of the images of the $c_i$ neighbors of $u_i$ in $\{u_1,\ldots,u_{i-1}\}$.
By (b) and $\xi_{c_i}\le1/20$, there are at least $\frac{19}{20}p^{c_i}|Z|$ such vertices in $Z$.
We now bound the number of vertices $w\in Z$ that violate (a) or (b) when chosen as $w_i$.
Fix a set $D\subseteq\{w_1,\ldots,w_{i-1}\}$, and write $j=|D|+1\le\Delta$.
By \eqref{eq:exclude}, there are at most $1000\Delta^2\eps^2p^{\Delta-1}n$ vertices $w\notin D$ for which $D\cup\{w\}$ is not typical.
Now suppose that $j\le h$, and set $U=\CN(D)\cap Z$ and $\theta=1/(21\Delta)$.
By (b), we have $|U|=(1\pm\xi_{j-1})p^{j-1}|Z|$.
As in the proof of Lemma~\ref{lem:typical}, the triangle inequality shows that $|\CN(D\cup\{w\})\cap Z|=d(w,U)=(1\pm\xi_j)p^j|Z|$ for every vertex $w\notin V_\theta(U)$.
Moreover, $|U|\ge\frac{19}{20}p^{j-1}|Z|\ge\frac{19}{20}\zeta p^{\Delta-1}n$, and \eqref{eq:bad} gives
\[
 |V_\theta(U)|\le\frac{2\beta^2}{\theta^2p^2|U|}\le\frac{1000\Delta^2\eps^2}\zeta p^{\Delta-1}n,
\]
where the last inequality holds as $\beta\le\eps p^\Delta n$.
There are at most $2^{\Delta-1}$ choices for $D$.
Hence the number of vertices $w\in Z$ that violate (a) or (b) is at most
\[
 2^{\Delta-1}\cdot1000\Delta^2\eps^2p^{\Delta-1}n+2^{\Delta-1}\cdot\frac{1000\Delta^2\eps^2}\zeta p^{\Delta-1}n
 \le\frac{1000\cdot2^\Delta\Delta^2\eps^2}\zeta p^{\Delta-1}n\le\frac\zeta{10}p^{\Delta-1}n\le\frac1{10}p^{c_i}|Z|,
\]
where the second inequality holds by \eqref{eq:epssmall}, and the last holds as $p^{c_i}|Z|\ge p^h|Z|\ge\zeta p^{\Delta-1}n$.
We also exclude the vertices $w_1,\ldots,w_{i-1}$.
So the number of choices for $w_i$ is at least
\[
 \Bigl(\frac{19}{20}-\frac1{10}\Bigr)p^{c_i}|Z|-\Delta\ge\frac12p^{c_i}|Z|,
\]
where the inequality holds as $p^{c_i}|Z|\ge\zeta qn$ and $qn\to\infty$ by \eqref{eq:scales}.

Every edge of $P$ is counted by exactly one of the numbers $c_i$, and so $\sum_{i=1}^rc_i=e$.
Multiplying over all $i\in[r]$, we obtain $t_P(Z)\ge2^{-r}p^e|Z|^r$.
Using $|W|\ge s\ge n/(20\Delta^3)$ if $Z=W$ and $|W\cap N(v)|\ge\zeta pn$ if $Z=W\cap N(v)$, we conclude that
\[
 t_P(W)\ge2^{-r}p^e\Bigl(\frac n{20\Delta^3}\Bigr)^r=(40\Delta^3)^{-r}p^en^r,\qquad
 t_P(W\cap N(v))\ge2^{-r}p^e(\zeta pn)^r=\Bigl(\frac\zeta2\Bigr)^rp^{e+r}n^r.
\]
This proves Claim~\ref{cl:tile-lower}.
\end{proof}

\begin{claim}\label{cl:tile-upper}
Fix the images of any $k$ vertices of $P$ that span $e'$ edges.
Then there are at most $\bigl(\frac{21}{20}\bigr)^{r-k}p^{e-e'}n^{r-k}$ ways to extend them to a typical labeled copy of $P$ in $V(G)$.
In particular, $t_P(V(G))\le\bigl(\frac{21}{20}\bigr)^rp^en^r$.
\end{claim}

\begin{proof}[Proof of Claim~\ref{cl:tile-upper}]
Order the remaining vertices of $P$ as $u_1,\ldots,u_{r-k}$.
We choose their images in this order, and only keep the choices that can be extended to a typical labeled copy of $P$.
Denote by $c_i$ the number of neighbors of $u_i$ whose images are fixed or chosen before the image of $u_i$.
The images of these $c_i$ neighbors form a typical set, and so there are at most $(1+\xi_{c_i})p^{c_i}n\le\frac{21}{20}p^{c_i}n$ choices for the image of $u_i$.
Every edge of $P$ that is not spanned by the $k$ fixed vertices is counted by exactly one of the numbers $c_i$, and so $\sum_{i=1}^{r-k}c_i=e-e'$.
Hence the number of extensions is at most
\[
 \prod_{i=1}^{r-k}\frac{21}{20}p^{c_i}n=\Bigl(\frac{21}{20}\Bigr)^{r-k}p^{e-e'}n^{r-k}.
\]
For $k=0$, this gives $t_P(V(G))\le\bigl(\frac{21}{20}\bigr)^rp^en^r$.
This proves Claim~\ref{cl:tile-upper}.
\end{proof}

We first show that a boundary packing exists.
We embed the blocks into $Z_0$ one after another.
Whenever a block has to be embedded, the set $W$ of unused vertices of $Z_0$ satisfies $|W|\ge|Z_0|-|B_0|=s$.
By Claim~\ref{cl:tile-lower}, there is a typical labeled copy of this block in $W$, and so the procedure yields a boundary packing.
Next, we prove (i).
Let $y\in I$ and $I'\subseteq I\setminus\{y\}$.
Fix the images of all blocks other than $P_y$, and denote by $W$ the set of the remaining vertices of $Z_0$.
Then $|W|\ge s$, and $\phi_y$ is uniformly distributed over the $t_{P_y}(W)$ typical labeled copies of $P_y$ in $W$.
By Claim~\ref{cl:tile-lower}, every map $f\colon V(P_y)\to Z_0$ satisfies
\[
 \PP\bigl(\phi_y=f\bigm|(\phi_z)_{z\in I\setminus\{y\}}\bigr)\le\frac1{t_{P_y}(W)}\le(40\Delta^3)^{r_y}p^{-e_y}n^{-r_y}.
\]
Averaging over the images of the blocks $P_z$ with $z\notin I'\cup\{y\}$, we obtain (i).

It remains to prove (ii).
We first show that every $y\in I$, every $I'\subseteq I\setminus\{y\}$ and every $w\in Z_0$ satisfy
\begin{equation}\label{eq:cover}
 \PP\bigl(w\in\phi(V(P_y))\bigm|(\phi_z)_{z\in I'}\bigr)\le\frac Kn.
\end{equation}
Fix $u\in V(P_y)$.
By Claim~\ref{cl:tile-upper} with $k=1$, at most $\bigl(\frac{21}{20}\bigr)^{r_y-1}p^{e_y}n^{r_y-1}$ typical labeled copies of $P_y$ map $u$ to $w$.
Summing (i) over these copies, we obtain
\[
 \PP\bigl(\phi(u)=w\bigm|(\phi_z)_{z\in I'}\bigr)
 \le\Bigl(\frac{21}{20}\Bigr)^{r_y-1}p^{e_y}n^{r_y-1}\cdot(40\Delta^3)^{r_y}p^{-e_y}n^{-r_y}
 \le\frac{(42\Delta^3)^\Delta}n.
\]
There are at most $\Delta$ choices for $u$.
By a union bound and $\Delta(42\Delta^3)^\Delta\le K$, we obtain \eqref{eq:cover}.

Now fix $v\in V(G)$, and enumerate $I$ as $y_1,\ldots,y_m$.
For $0\le j\le m$, we denote by $\mathcal F_j$ the $\sigma$-field generated by $\phi_{y_1},\ldots,\phi_{y_j}$, and define
\[
 D_j=\Bigl|\bigl(N(v)\cap Z_0\bigr)\setminus\bigcup_{i=1}^j\phi(V(P_{y_i}))\Bigr|.
\]
By \eqref{eq:cover}, each of the $D_j$ vertices counted here lies in $\phi(V(P_{y_{j+1}}))$ with conditional probability at most $K/n$.
It follows that $\E(D_{j+1}\mid\mathcal F_j)\ge(1-K/n)D_j$, and so $\widetilde D_j=(1-K/n)^{-j}D_j$ is a submartingale.
As $m\le n/2$, we have $(1-K/n)^m\ge e^{-K}$.
Moreover, $0\le D_j\le n$ and $0\le D_j-D_{j+1}\le\Delta\le K$, which gives $|D_{j+1}-(1-K/n)D_j|\le K$.
Therefore, $|\widetilde D_{j+1}-\widetilde D_j|\le Ke^K$.
Set $d_*=e^{-K}D_0/2$.
If $D_m<d_*$, then $\widetilde D_m\le e^KD_m<\widetilde D_0-D_0/2$.
Applying Lemma~\ref{lem:azuma} with $\rho=D_0/2$ and $w=Ke^K$, we obtain
\[
 \PP(D_m<d_*)\le\exp\Bigl(-\frac{D_0^2}{8mK^2e^{2K}}\Bigr)\le e^{-\zeta^2p^2n},
\]
where the last inequality holds as $D_0\ge apn/(160\Delta^3)$, $m\le n$ and $204800\Delta^6K^2\le e^{4K}$.
For every $1\le j\le m$, define $Y_j=p^{\Delta-r_{y_j}}\one_{\{\phi(V(P_{y_j}))\subseteq N(v)\}}$.
Then \eqref{eq:col} holds for $v$ if and only if $\sum_{j=1}^mY_j\ge\zeta^{\Delta+1}qn$.

\begin{claim}\label{cl:tile-step}
For every $0\le j<m$, we have $\E(Y_{j+1}\mid\mathcal F_j)\ge24\Delta^5\zeta^{\Delta+1}q$ whenever $D_j\ge d_*$.
\end{claim}

\begin{proof}[Proof of Claim~\ref{cl:tile-step}]
Fix the maps $\phi_{y_1},\ldots,\phi_{y_j}$, and suppose that $D_j\ge d_*$.
Denote by $W$ the set of vertices of $Z_0$ that are not covered by the images of the blocks $P_z$ with $z\in I\setminus\{y_{j+1}\}$, and write $X=|W\cap N(v)|$.
Clearly, $0\le X\le D_j$.
We expose the images of $P_{y_{j+2}},\ldots,P_{y_m}$ one after another.
Applying \eqref{eq:cover} in each step, we see that each of the $D_j$ vertices lies in $W$ with conditional probability at least $(1-K/n)^m\ge e^{-K}$.
Hence $\E(X\mid\mathcal F_j)\ge e^{-K}D_j$.
Together with $X\le D_j$, this gives
\[
 e^{-K}D_j\le \E(X\mid\mathcal F_j)
 \le \frac{e^{-K}D_j}{2}
    +D_j\PP\Bigl(X\ge\frac{e^{-K}D_j}{2}\Bigm|\mathcal F_j\Bigr),
\]
and so $\PP(X\ge e^{-K}D_j/2\mid\mathcal F_j)\ge e^{-K}/2$.
Now suppose that $X\ge e^{-K}D_j/2$.
Then
\[
 |W\cap N(v)|=X\ge\frac{e^{-K}d_*}2=\frac{e^{-2K}D_0}4\ge\zeta pn,
\]
where the last inequality holds as $D_0\ge apn/(160\Delta^3)$ and $e^K\ge640\Delta^3$.
Write $P=P_{y_{j+1}}$, $r=r_{y_{j+1}}$ and $e=e_{y_{j+1}}$.
Given the images of all other blocks, the image of $P$ is uniformly distributed over the $t_P(W)$ typical labeled copies of $P$ in $W$.
By Claims~\ref{cl:tile-lower} and~\ref{cl:tile-upper}, it is contained in $N(v)$ with conditional probability
\[
 \frac{t_P(W\cap N(v))}{t_P(W)}\ge\frac{\bigl(\frac\zeta2\bigr)^rp^{e+r}n^r}{\bigl(\frac{21}{20}\bigr)^rp^en^r}=\Bigl(\frac{10\zeta}{21}\Bigr)^rp^r\ge\Bigl(\frac\zeta3\Bigr)^\Delta p^r.
\]
Multiplying by $p^{\Delta-r}$ and averaging over the images of the other blocks, we obtain
\[
 \E(Y_{j+1}\mid\mathcal F_j)\ge\frac{e^{-K}}2\Bigl(\frac\zeta3\Bigr)^\Delta q\ge24\Delta^5\zeta^{\Delta+1}q,
\]
where the last inequality holds as $\zeta\le e^{-3K}$ and $e^{2K}\ge48\cdot3^\Delta\Delta^5$.
This proves Claim~\ref{cl:tile-step}.
\end{proof}

Note that $0\le Y_j\le1$ for every $1\le j\le m$, and that $e^{-u}\le1-(1-e^{-1})u$ for $0\le u\le1$ by convexity.
Together with Claim~\ref{cl:tile-step} and $24(1-e^{-1})\ge15$, this shows that
\[
 \E(e^{-Y_{j+1}}\mid\mathcal F_j)\le1-(1-e^{-1})\E(Y_{j+1}\mid\mathcal F_j)\le1-15\Delta^5\zeta^{\Delta+1}q\le e^{-15\Delta^5\zeta^{\Delta+1}q}
\]
whenever $D_j\ge d_*$.
Clearly, $D_{j+1}\ge d_*$ implies $D_j\ge d_*$.
It follows that
\[
 \E\Bigl(e^{-\sum_{i\le j+1}Y_i}\one_{\{D_{j+1}\ge d_*\}}\Bigr)
 \le e^{-15\Delta^5\zeta^{\Delta+1}q}\,\E\Bigl(e^{-\sum_{i\le j}Y_i}\one_{\{D_j\ge d_*\}}\Bigr)
\]
for every $0\le j<m$.
Iterating this and using $m\ge n/(12\Delta^5)$, we obtain
\[
 \E\Bigl(e^{-\sum_{i\le m}Y_i}\one_{\{D_m\ge d_*\}}\Bigr)\le e^{-15\Delta^5\zeta^{\Delta+1}qm}\le e^{-\frac54\zeta^{\Delta+1}qn}.
\]
By Markov's inequality, it follows that
\[
 \PP\Bigl(\sum_{i\le m}Y_i<\zeta^{\Delta+1}qn,\ D_m\ge d_*\Bigr)\le e^{\zeta^{\Delta+1}qn}\cdot e^{-\frac54\zeta^{\Delta+1}qn}=e^{-\frac14\zeta^{\Delta+1}qn}.
\]
Together with $\PP(D_m<d_*)\le e^{-\zeta^2p^2n}$, this shows that \eqref{eq:col} fails for $v$ with probability at most $e^{-\frac14\zeta^{\Delta+1}qn}+e^{-\zeta^2p^2n}$.
By \eqref{eq:scales}, we have $p^2n\ge qn\ge2^{-\Delta}n^{1/3}$.
Hence, by a union bound, the probability that \eqref{eq:col} fails for some $v\in V(G)$ is at most
\[
 n\Bigl(e^{-\frac14\zeta^{\Delta+1}qn}+e^{-\zeta^2p^2n}\Bigr)=o(1).
\]
This proves (ii).
\end{proof}

From now on, $\phi$ is a boundary packing chosen uniformly at random, and we embed $B_0$ according to $\phi$.
We next embed $X_1,\ldots,X_t$ in this order, and we still write $\phi$ for the partial embedding constructed so far.
We call the embedding of $X_j$ \emph{step~$j$}.
Throughout, we maintain the following invariant.
For every $u\in V(F)$ and every set $Q\subseteq N_F(u)$ of embedded vertices, the set $\phi(Q)$ is typical.
This holds after the embedding of $B_0$, since $N_F(u)\cap B_0$ lies in a single block and $\phi$ maps this block to a typical labeled copy.

For $j\in[t]$ and $x\in X_j$, we denote by $C_x$ the set of vertices in $B_0\cup\bigcup_{i<j}X_i$ at distance one or two from $x$ in $F$.
Thus $Q_x\subseteq C_x$.
An injective map $f\colon C_x\to V(G)$ with $f(C_x\cap B_0)\subseteq Z_0$ and $f(C_x\cap X_i)\subseteq Z_i$ for every $i<j$ is \emph{admissible} if $f(Q)$ is typical for every $u\in\{x\}\cup N_F(x)$ and every $Q\subseteq C_x\cap N_F(u)$.
By the invariant, the restriction $\phi|_{C_x}$ is admissible once $B_0,X_1,\ldots,X_{j-1}$ have been embedded.
For an admissible map $f$, define $A_x(f)=Z_j\cap\CN(f(Q_x))$.
The vertices in $A_x(f)$ are called the \emph{candidates} for $x$.
A candidate $v$ is \emph{valid} if $f(Q)\cup\{v\}$ is typical for every $u\in N_F(x)$ and every $Q\subseteq C_x\cap N_F(u)$.
We denote by $A_x^+(f)$ the set of valid candidates.

The set $f(Q_x)$ is typical, and so it has at least $p^{k_x}n/(100\Delta^3)$ common neighbors in $Z_j$.
There are at most $\Delta2^{\Delta-1}$ choices for $u$ and $Q$ in the definition of a valid candidate.
For each of them, $f(Q)$ is a typical set of size at most $\Delta-1$, and \eqref{eq:exclude} shows that $f(Q)\cup\{v\}$ is not typical for at most $1000\Delta^2\eps^2p^{\Delta-1}n$ vertices $v\in Z_j$.
Hence at most $500\cdot2^\Delta\Delta^3\eps^2p^{\Delta-1}n$ candidates are not valid.
Together with \eqref{eq:epssmall}, this gives
\begin{equation}\label{eq:legal}
 |A_x(f)|\ge\frac{p^{k_x}n}{100\Delta^3},\qquad
 |A_x(f)\setminus A_x^+(f)|\le\frac{p^{\Delta-1}n}{8000\Delta^6}.
\end{equation}
In particular, $|A_x^+(f)|\ge p^{k_x}n/(200\Delta^3)$, as $k_x\le\Delta-1$.
Recall that distinct vertices of $X_j$ are at distance at least three in $F$.
Hence $X_j$ is independent, and every set $N_F(u)$ contains at most one vertex of $X_j$.
Moreover, if $x\in N_F(u)\cap X_j$, then all vertices of $N_F(u)$ embedded before step~$j$ lie in $C_x$.
Therefore, every injection from $X_j$ to $Z_j$ that maps each $x\in X_j$ to a valid candidate in $A_x^+(\phi|_{C_x})$ extends $\phi$ to an embedding of $F[B_0\cup X_1\cup\cdots\cup X_j]$ and preserves the invariant.

We now define the lists, where $\ell$ is the constant fixed at the beginning of this section.
Each $x\in X_j$ is assigned a uniformly random permutation $\pi_x$ of $Z_j$.
All these permutations with $x\in X_1\cup\cdots\cup X_t$ are independent of each other and of the boundary packing.
For an admissible map $f\colon C_x\to V(G)$, the list $L_x(f)$ consists of the first $\ell$ vertices of $A_x^+(f)$ in the order given by $\pi_x$.
There are at least $\ell$ such vertices, as $|A_x^+(f)|\ge p^{k_x}n/(200\Delta^3)\ge qn/(200\Delta^3)$ and $qn\to\infty$ by \eqref{eq:scales}.
If $f$ is not admissible, then we set $L_x(f)=\varnothing$.
For each $j\in[t]$, fix a linear order on the injections from $X_j$ to $Z_j$.
In step~$j$, we embed $X_j$ according to the first injection in this order that maps every $x\in X_j$ to a vertex of $L_x(\phi|_{C_x})$.
If there is such an injection, then we say that step~$j$ \emph{succeeds}.
In this case, the invariant is preserved, as the lists consist of valid candidates.
Otherwise, step~$j$ \emph{fails}, and we stop.

To treat the set $T$ in the same way, we write $X_{t+1}=T$, and define $Q_y=N_F(y)$ and $k_y=|Q_y|$ for every $y\in T$.
For $j\in[t+1]$ and $y\in X_j$, we denote by $H_y$ the smallest subset of $V(F)\setminus T$ that contains $Q_y$ and has the following two properties.
\begin{enumerate}
 \item[(i)] If $x\in H_y\setminus B_0$, then $C_x\subseteq H_y$.
 \item[(ii)] If $z\in I$ and $H_y\cap V(P_z)\ne\varnothing$, then $V(P_z)\subseteq H_y$.
\end{enumerate}
Clearly, $H_y\subseteq B_0\cup X_1\cup\cdots\cup X_{j-1}$.
Write $e(H_y)=e(F[H_y])$.

We first bound the size of $H_y$.
By the minimality of $H_y$, every vertex of $H_y$ can be reached from a vertex of $Q_y$ by moving repeatedly from a vertex $x\in H_y\setminus B_0$ to a vertex of $C_x$ and then, possibly, moving once inside a block.
Each move from $x$ to a vertex of $C_x$ covers a distance of at most two in $F$ and leads to a class with a smaller index or to $B_0$.
Hence there are at most $t$ such moves.
Any two vertices of a block have a common neighbor, namely the center of the block, and so the move inside a block also covers a distance of at most two.
The vertices of $Q_y$ are neighbors of $y$.
Thus every vertex of $H_y$ is at distance at most $1+2t+2=2\Delta^2+5$ from $y$ in $F$, and we obtain
\[
 |H_y|\le\sum_{i=0}^{2\Delta^2+5}\Delta^i\le2\Delta^{2\Delta^2+5}.
\]
By the definition of $K$, it follows that $(210\Delta^3\ell)^{|H_y|}\le K$.
Moreover, if $H_y\cap H_z\ne\varnothing$ for some $z\in X_j$, then the distance between $y$ and $z$ in $F$ is at most $4\Delta^2+10$.
Hence, for every $y\in X_j$, there are at most $2\Delta^{4\Delta^2+10}$ vertices $z\in X_j$ with $H_y\cap H_z\ne\varnothing$, including $y$ itself.

Now fix $j\in[t+1]$ and $y\in X_j$, and write $H=H_y$.
The \emph{inputs} of $H$ are the maps $\phi_z$ for all nonempty blocks $P_z$ contained in $H$ and the permutations $\pi_x$ for all $x\in H\setminus B_0$.
A \emph{branch} on $H$ is a map $\tau\colon H\setminus B_0\to[\ell]$, and we write $\tau_x$ for the image of $x$ under $\tau$.
Given the inputs of $H$, every branch $\tau$ yields a map $\psi_\tau$ from $H$ to $V(G)$ as follows.
On $H\cap B_0$, the map $\psi_\tau$ agrees with $\phi$.
Then we go through the vertices $x\in H\setminus B_0$ in the order of the classes $X_1,\ldots,X_{j-1}$, and $\psi_\tau(x)$ is the $\tau_x$th vertex of the list $L_x(\psi_\tau|_{C_x})$ in the order given by $\pi_x$.
We say that $\tau$ \emph{survives} if none of these lists is empty and $\psi_\tau$ is injective.

Suppose that $\tau$ survives.
Then every vertex $\psi_\tau(x)$ with $x\in H\setminus B_0$ is a valid candidate in $A_x^+(\psi_\tau|_{C_x})$, and so $\psi_\tau$ preserves all edges of $F[H]$.
Moreover, for every $u\in V(F)$ and every $Q\subseteq N_F(u)\cap H$, the set $\psi_\tau(Q)$ is typical.
If $Q\subseteq B_0$, then this holds as $Q$ is contained in a single block.
Otherwise, let $x$ be the vertex of $Q\setminus B_0$ whose class has the largest index.
Then $Q\setminus\{x\}\subseteq C_x$, and $\psi_\tau(Q)$ is typical by the definition of a valid candidate.
A $\sigma$-field is \emph{external} to $H$ if it is generated by some of the maps $\phi_z$ with $z\in I$ and some of the permutations $\pi_x$, none of which is an input of $H$.

\begin{lem}\label{lem:branch}
Let $\tau$ be a branch on $H=H_y$, and let $\mathcal F$ be a $\sigma$-field external to $H$.
For every map $f_0\colon Q_y\to V(G)$, the event $\mathcal B(f_0)$ that $\tau$ survives and $\psi_\tau$ agrees with $f_0$ on $Q_y$ satisfies
\begin{equation}\label{eq:branch}
 \PP\bigl(\mathcal B(f_0)\bigm|\mathcal F\bigr)\le(210\Delta^3)^{|H|}p^{-e(F[Q_y])}n^{-k_y}
       \prod_{uw\in E(F[Q_y])} A_{f_0(u) f_0(w)} .
\end{equation}
\end{lem}

\begin{proof}
Throughout the proof, we fix the values of the maps and permutations that generate $\mathcal F$.
For an injective map $f\colon H\to V(G)$, we write $\PP(\psi_\tau=f\mid\mathcal F)$ for the conditional probability that $\tau$ survives and $\psi_\tau=f$.
We first bound this probability.
Expose the images of the blocks contained in $H$ one after another, and recall that the permutations $\pi_x$ are independent of the boundary packing.
Given $\mathcal F$ and the images of the previous blocks, Lemma~\ref{lem:tile}(i) shows that $\phi$ agrees with $f$ on the next block $P$ with probability at most $(40\Delta^3)^{|V(P)|}p^{-e(P)}n^{-|V(P)|}$.
Next, consider the vertices $x\in H\setminus B_0$ in the order of their classes, and suppose that $\psi_\tau$ agrees with $f$ on $C_x$.
If $f|_{C_x}$ is admissible, then the $\tau_x$th vertex of $L_x(f|_{C_x})$ is uniformly distributed on $A_x^+(f|_{C_x})$.
By \eqref{eq:legal}, it equals $f(x)$ with conditional probability at most $200\Delta^3/(p^{k_x}n)$.
If $f|_{C_x}$ is not admissible, then $\tau$ does not survive.
Every edge of $F[H]$ either lies in a block or joins a vertex $x\in H\setminus B_0$ to a vertex of $Q_x\subseteq H$.
Hence the numbers $e(P)$ of all blocks $P$ contained in $H$ and the numbers $k_x$ of all $x\in H\setminus B_0$ add up to $e(H)$.
Multiplying the above bounds, we obtain
\[
 \PP(\psi_\tau=f\mid\mathcal F)\le(200\Delta^3)^{|H|}p^{-e(H)}n^{-|H|}.
\]

Denote by $\Phi$ the set of all injective maps $f\colon H\to V(G)$ that agree with $f_0$ on $Q_y$ and satisfy $\PP(\psi_\tau=f\mid\mathcal F)>0$.
As shown above, every $f\in\Phi$ preserves all edges of $F[H]$, and $f(Q)$ is typical for every $u\in V(F)$ and every $Q\subseteq N_F(u)\cap H$.
If $f_0$ does not preserve all edges of $F[Q_y]$, then $\Phi=\varnothing$ and $\PP(\mathcal B(f_0)\mid\mathcal F)=0$.
So suppose that $f_0$ preserves all edges of $F[Q_y]$.
Then the product in \eqref{eq:branch} is equal to $1$.
To bound $|\Phi|$, we choose the images of the vertices in $H\setminus Q_y$ one after another in an arbitrary order, and only keep the choices that can be extended to a map in $\Phi$.
Suppose that the next vertex has $c$ neighbors in $H$ whose images are already determined.
These images form a typical set, and so there are at most $\frac{21}{20}p^cn$ choices for the image of this vertex.
The sum of the numbers $c$ over all vertices in $H\setminus Q_y$ is $e(H)-e(F[Q_y])$.
Therefore,
\[
 |\Phi|\le\Bigl(\frac{21}{20}\Bigr)^{|H|}p^{e(H)-e(F[Q_y])}n^{|H|-k_y}.
\]
Summing over all $f\in\Phi$, we conclude that
\[
 \PP\bigl(\mathcal B(f_0)\bigm|\mathcal F\bigr)=\sum_{f\in\Phi}\PP(\psi_\tau=f\mid\mathcal F)\le|\Phi|\cdot(200\Delta^3)^{|H|}p^{-e(H)}n^{-|H|}\le(210\Delta^3)^{|H|}p^{-e(F[Q_y])}n^{-k_y}.
\]
This proves \eqref{eq:branch}.
\end{proof}

We now define the matrices to which the results of Section~\ref{sec:moment} will be applied.
Let $j\in[t+1]$.
Set $h=\Delta-1$, $g=1$ and $U=Z_j$ if $j\le t$, and set $h=\Delta$, $g=p$ and $U=V(G)$ if $j=t+1$.
Then $k_y\le h$ for every $y\in X_j$.
If steps $1,\ldots,j-1$ succeed, then the \emph{candidate matrix} $W_j$ has rows indexed by $X_j$ and columns indexed by $U$, and its entries are
\[
 W_j(y,v)=p^{h-k_y}\one_{\{v\in\CN(\phi(Q_y))\}}.
\]
For $y\in X_j$, we denote by $z_y=(W_j(y,v)-p^h)_{v\in U}$ the row of $W_j-p^hJ$ indexed by $y$, written as a column vector.
For a branch $\tau$ on $H_y$, we define $z_{y,\tau}$ in the same way with $\psi_\tau$ in place of $\phi$, that is,
\[
 z_{y,\tau}=\bigl(p^{h-k_y}\one_{\{v\in\CN(\psi_\tau(Q_y))\}}-p^h\bigr)_{v\in U}
\]
if $\tau$ survives, and $z_{y,\tau}=0$ otherwise.
Define
\[
 \cM_y=\sum_{\tau}z_{y,\tau}z_{y,\tau}^\top,
\]
where the sum is over all branches $\tau$ on $H_y$.
Note that $\cM_y$ is determined by the inputs of $H_y$.
If steps $1,\ldots,j-1$ succeed, then $\phi$ maps every $x\in H_y\setminus B_0$ to a vertex of $L_x(\phi|_{C_x})$.
Taking $\tau_x$ to be the position of $\phi(x)$ in this list, we obtain a branch $\tau$ that survives and satisfies $\psi_\tau=\phi|_{H_y}$.
Then $z_y=z_{y,\tau}$, and hence $z_yz_y^\top\preceq\cM_y$.

The next lemma is a standard tail bound for sums of random positive semidefinite matrices.
It follows from Lemma~\ref{lem:GT}.

\begin{lem}\label{lem:psd}
Let $M_1,\ldots,M_k$ be random real symmetric matrices of the same order $n'\le n$ that are adapted to a filtration $(\mathcal F_i)_{i=0}^k$.
If $b>0$ and $u\ge0$ satisfy $0\preceq M_i\preceq bI_{n'}$ and $\E(M_i\mid\mathcal F_{i-1})\preceq uI_{n'}$ for every $i\in[k]$, then
\[
 \PP\Bigl(\Bigl\|\sum_{i=1}^kM_i\Bigr\|>2ku+3b\log n\Bigr)\le n^{-2}.
\]
\end{lem}

\begin{proof}
Note that $e^\theta\le1+(e-1)\theta$ for $0\le\theta\le1$ by convexity.
By the spectral theorem and $0\preceq M_i\preceq bI_{n'}$, it follows that
\[
 \E(e^{\frac{M_i}b}\mid\mathcal F_{i-1})
 \preceq I_{n'}+\frac{e-1}{b}\E(M_i\mid\mathcal F_{i-1})
 \preceq\Bigl(1+\frac{(e-1)u}b\Bigr)I_{n'}
 \preceq e^{\frac{(e-1)u}b}I_{n'}.
\]
For $0\le i\le k$, define $\Sigma_i=\frac1b\sum_{j=1}^iM_j$.
Then $\Sigma_{i-1}$ is $\mathcal F_{i-1}$-measurable.
Applying Lemma~\ref{lem:GT} to $\Sigma_{i-1}$ and $M_i/b$, we obtain
\[
 \E(\tr e^{\Sigma_i}\mid\mathcal F_{i-1})
 \le \tr\Bigl(e^{\Sigma_{i-1}}\E(e^{\frac{M_i}b}\mid\mathcal F_{i-1})\Bigr)
 \le e^{\frac{(e-1)u}b}\tr e^{\Sigma_{i-1}} ,
\]
where the last inequality holds as $\tr(MX)\le\tr(MY)$ for $M\succeq0$ and $X\preceq Y$.
Iterating this and using $\tr e^{\Sigma_0}=n'\le n$, we obtain $\E\tr e^{\Sigma_k}\le ne^{(e-1)ku/b}$.
As $\Sigma_k\succeq0$, we have $e^{\|\Sigma_k\|}\le\tr e^{\Sigma_k}$.
By Markov's inequality,
\[
 \PP\Bigl(\|\Sigma_k\|>\frac{2ku}b+3\log n\Bigr)\le\frac{\E\tr e^{\Sigma_k}}{n^3e^{\frac{2ku}b}}\le n^{-2}e^{-\frac{(3-e)ku}b}\le n^{-2}.
\]
Multiplying the inequality for $\|\Sigma_k\|$ by $b$, we obtain the lemma.
\end{proof}

For $j\in[t+1]$, we denote by $\mathcal G_{j-1}$ the $\sigma$-field generated by the boundary packing and the permutations $\pi_x$ with $x\in X_1\cup\cdots\cup X_{j-1}$.

\begin{lem}\label{lem:norm}
For every $j\in[t+1]$, there is an event $\cE_j\in\mathcal G_{j-1}$ with $\PP(\cE_j)=1-o(1)$ such that, if $\cE_j$ occurs and steps $1,\ldots,j-1$ succeed, then
\begin{equation}\label{eq:norm}
 \|W_j-p^hJ\|\le K\bigl(\sqrt g\,\Lambda+\sqrt{p^hn\log n}\bigr).
\end{equation}
\end{lem}

\begin{proof}
Fix $j\in[t+1]$.
The following claim verifies the assumptions of Lemma~\ref{lem:psd}.

\begin{claim}\label{cl:matrixinputs}
Let $y\in X_j$, and let $\mathcal F$ be a $\sigma$-field external to $H_y$.
Then
\[
 \E(\cM_y\mid\mathcal F)\preceq2^{\Delta^2}Kg\frac{\Lambda^2}{n}I_{|U|},\qquad
 0\preceq\cM_y\preceq Kp^hnI_{|U|}.
\]
\end{claim}

\begin{proof}[Proof of Claim~\ref{cl:matrixinputs}]
Write $r=k_y$.
If $r=0$, then $\CN(\varnothing)=V(G)$ gives $z_{y,\tau}=0$ for every branch $\tau$, and the claim is trivial.
So suppose that $r\ge1$, and write $Q_y=\{u_1,\ldots,u_r\}$.
Fix a branch $\tau$ on $H_y$.
For $x=(x_1,\ldots,x_r)\in V(G)^r$, we denote by $\mu(x)$ the conditional probability given $\mathcal F$ that $\tau$ survives and $\psi_\tau(u_i)=x_i$ for every $i\in[r]$.
Then $\mu$ is a subprobability measure on $V(G)^r$.
We identify $F[Q_y]$ with a graph on $[r]$ by identifying $u_i$ with $i$.
By \eqref{eq:branch}, $\mu$ satisfies the assumption of Lemma~\ref{lem:moment} for this graph and $K_0=(210\Delta^3)^{|H_y|}$.
Denote by $R$ the $|U|\times n$ matrix that restricts a vector indexed by $V(G)$ to the coordinates in $U$.
If $\tau$ survives and $x$ is the tuple of the images of $u_1,\ldots,u_r$, then $z_{y,\tau}=p^{h-r}Rz(x)$, where $z(x)=\one_{\CN(\{x_1,\ldots,x_r\})}-p^r\one$ is the vector in Lemma~\ref{lem:moment}.
Hence
\[
 \E(z_{y,\tau}z_{y,\tau}^\top\mid\mathcal F)=p^{2(h-r)}R\,(\E_\mu zz^\top)R^\top.
\]
We next show that
\[
 p^{2(h-r)}\E_\mu zz^\top\preceq2^{\Delta^2}(210\Delta^3)^{|H_y|}g\frac{\Lambda^2}nI_n.
\]
If $h=\Delta-1$, then $g=1$ and $p^{2(h-r)}\le1$, and this follows from \eqref{eq:moment-all}.
If $h=\Delta$ and $r\le\Delta-1$, then $p^{2(h-r)}\le p^2\le p=g$, and we use \eqref{eq:moment-all} again.
If $h=r=\Delta$, then $y\in T$ has degree $\Delta$ in $F$.
As $F$ has no $K_{\Delta+1}$ component, the graph $F[N_F(y)]$ contains a non-edge, and \eqref{eq:moment-nonedge} supplies the factor $p=g$.
Note that $RR^\top=I_{|U|}$ and that there are at most $\ell^{|H_y|}$ branches on $H_y$.
Summing over all branches, we obtain
\[
 \E(\cM_y\mid\mathcal F)\preceq2^{\Delta^2}(210\Delta^3\ell)^{|H_y|}g\frac{\Lambda^2}nI_{|U|}\preceq2^{\Delta^2}Kg\frac{\Lambda^2}nI_{|U|}.
\]
Clearly, $\cM_y\succeq0$.
If $\tau$ survives, then $\psi_\tau(Q_y)$ is a typical set of size $r$, and so it has at most $\frac{21}{20}p^rn$ common neighbors.
It follows that
\[
 \|z_{y,\tau}\|^2\le p^{2(h-r)}\cdot\frac{21}{20}p^rn+p^{2h}n\le3p^hn,
\]
where the last inequality holds as $r\le h$.
Hence $z_{y,\tau}z_{y,\tau}^\top\preceq3p^hnI_{|U|}$ for every branch $\tau$ on $H_y$.
Summing over all branches, we obtain $\cM_y\preceq3\ell^{|H_y|}p^hnI_{|U|}\preceq Kp^hnI_{|U|}$.
This proves Claim~\ref{cl:matrixinputs}.
\end{proof}

Every set $H_y$ with $y\in X_j$ intersects at most $2\Delta^{4\Delta^2+10}$ of the sets $H_z$ with $z\in X_j$, including itself.
Hence we can greedily partition $X_j$ into at most $2\Delta^{4\Delta^2+10}$ parts such that the sets $H_y$ with $y$ in the same part are pairwise disjoint.
Fix one of these parts, and enumerate it as $y_1,\ldots,y_k$.
Let $\mathcal F_0$ be the trivial $\sigma$-field, and for $i\in[k]$, let $\mathcal F_i$ be the $\sigma$-field generated by the inputs of $H_{y_1},\ldots,H_{y_i}$.
Then $\cM_{y_i}$ is $\mathcal F_i$-measurable.
The sets $H_{y_1},\ldots,H_{y_k}$ are pairwise disjoint, and so $\mathcal F_{i-1}$ is external to $H_{y_i}$.
By Claim~\ref{cl:matrixinputs}, we may apply Lemma~\ref{lem:psd} with $M_i=\cM_{y_i}$, $b=Kp^hn$ and $u=2^{\Delta^2}Kg\Lambda^2/n$.
Hence, with probability at least $1-n^{-2}$, we have
\begin{equation}\label{eq:onepart}
 \Bigl\|\sum_{i=1}^{k}\cM_{y_i}\Bigr\|
 \le 2ku+3b\log n
 \le 2^{\Delta^2+1}K\bigl(g\Lambda^2+p^hn\log n\bigr),
\end{equation}
where the last inequality holds as $k\le n$.
Denote by $\cE_j$ the event that \eqref{eq:onepart} holds for every part.
By a union bound over all parts, we have $\PP(\cE_j)\ge1-2\Delta^{4\Delta^2+10}n^{-2}=1-o(1)$.
Moreover, $\cE_j\in\mathcal G_{j-1}$, as $H_y\subseteq B_0\cup X_1\cup\cdots\cup X_{j-1}$ for every $y\in X_j$.

Now suppose that $\cE_j$ occurs and that steps $1,\ldots,j-1$ succeed.
Recall that the vectors $z_y$ are the rows of $W_j-p^hJ$ and that $z_yz_y^\top\preceq\cM_y$ for every $y\in X_j$.
Hence
\[
 (W_j-p^hJ)^\top(W_j-p^hJ)=\sum_{y\in X_j}z_yz_y^\top\preceq\sum_{y\in X_j}\cM_y.
\]
By the triangle inequality and \eqref{eq:onepart}, it follows that
\[
 \|W_j-p^hJ\|^2\le\Bigl\|\sum_{y\in X_j}\cM_y\Bigr\|\le2\Delta^{4\Delta^2+10}\cdot2^{\Delta^2+1}K\bigl(g\Lambda^2+p^hn\log n\bigr)\le K^2\bigl(g\Lambda^2+p^hn\log n\bigr),
\]
where the last inequality holds as $2^{\Delta^2+2}\Delta^{4\Delta^2+10}\le K$.
Taking square roots, we obtain \eqref{eq:norm}.
\end{proof}

\begin{lem}\label{lem:intermediate}
With positive probability, steps $1,\ldots,t$ succeed, $\cE_{t+1}$ occurs, and \eqref{eq:col} holds for every $v\in V(G)$.
\end{lem}

\begin{proof}
For $0\le j\le t$, we denote by $\cS_j$ the event that steps $1,\ldots,j$ succeed, where $\cS_0$ is the certain event.
The boundary packing and the permutations $\pi_x$ with $x\in X_1\cup\cdots\cup X_j$ determine the embeddings in steps $1,\ldots,j$, and so $\cS_j\in\mathcal G_j$.

\begin{claim}\label{cl:step}
For every $j\in[t]$, we have $\PP(\cS_j\mid\mathcal G_{j-1})\ge\frac12$ whenever $\cS_{j-1}\cap\cE_j$ occurs.
\end{claim}

\begin{proof}[Proof of Claim~\ref{cl:step}]
Fix the boundary packing and the permutations $\pi_x$ with $x\in X_1\cup\cdots\cup X_{j-1}$ such that $\cS_{j-1}\cap\cE_j$ occurs.
For $x\in X_j$, write $A_x=A_x(\phi|_{C_x})$ and $A_x^+=A_x^+(\phi|_{C_x})$.
Let $\Gamma$ be the bipartite graph with bipartition $(X_j,Z_j)$ in which the neighborhood of every $x\in X_j$ is $A_x$.
We verify the assumptions of Lemma~\ref{lem:list} for $\Gamma$ with $a_0=1/(100\Delta^3)$, $\gamma=1/(20\Delta^3)$ and $d=\Delta-1$.
By Lemma~\ref{lem:pools}(i), we have $|Z_j|-|X_j|=s\ge\gamma n$.
Moreover, \eqref{eq:legal} and $k_x\le\Delta-1$ give $|A_x|\ge a_0p^{k_x}n\ge a_0p^{\Delta-1}n$ for every $x\in X_j$.

Next, we bound $\|P-J/|Z_j|\|$, where $P$ is the row-normalized biadjacency matrix of $\Gamma$.
Recall that $q_-=p^{\Delta-1}$.
By definition, $W_j$ is obtained from the biadjacency matrix of $\Gamma$ by multiplying each row $x\in X_j$ by $p^{\Delta-1-k_x}$, and $p^{\Delta-1-k_x}|A_x|\ge q_-n/(100\Delta^3)$ by \eqref{eq:legal}.
Applying Lemma~\ref{lem:projection} with $\rho=q_-n/(100\Delta^3)$ and $q_0=q_-$, and then \eqref{eq:norm} with $h=\Delta-1$ and $g=1$, we obtain
\begin{align*}
 \Bigl\|P-\frac J{|Z_j|}\Bigr\|&\le\frac{100\Delta^3}{q_-n}\|W_j-q_-J\|\\
 &\le100\Delta^3K\biggl(\frac{\Lambda}{q_- n}+\sqrt{\frac{\log n}{q_- n}}\biggr)\\
 &\le100\Delta^3K\biggl(\kappa+\sqrt{\frac{\log n}{qn}}\biggr)\sqrt p,
\end{align*}
where the last inequality holds by \eqref{eq:scales} and $q=pq_-$.
By \eqref{eq:kappa}, we have $100\Delta^3K\kappa\le1/(2\ell)\le\eta/2$, where the last inequality holds as $\eta\ell\ge1$ by \eqref{eq:listconst}.
Together with $qn/\log n\to\infty$, this gives $\|P-J/|Z_j|\|\le\eta\sqrt p$.

Finally, we delete the edges of $\Gamma$ between $x$ and $A_x\setminus A_x^+$ for every $x\in X_j$.
By \eqref{eq:legal}, we delete at most $p^{\Delta-1}n/(8000\Delta^6)\le|A_x|/(80\Delta^3)=\frac\gamma4|A_x|$ edges at each $x\in X_j$, as required in the setup of Lemma~\ref{lem:list}.
The permutations $\pi_x$ with $x\in X_j$ are independent of $\mathcal G_{j-1}$ and of each other.
Hence the lists $L_x(\phi|_{C_x})$ with $x\in X_j$ have the same distribution as the lists $L(x)$ in Lemma~\ref{lem:list}.
By Lemma~\ref{lem:list}, with conditional probability at least $\frac12$, there is an injection from $X_j$ to $Z_j$ that maps every $x\in X_j$ to a vertex of $L_x(\phi|_{C_x})$.
In this case, step~$j$ succeeds.
This proves Claim~\ref{cl:step}.
\end{proof}

By Claim~\ref{cl:step} and $\PP(\cE_j)=1-o(1)$, every $j\in[t]$ satisfies
\[
 \PP(\cS_j)\ge\frac12\PP(\cS_{j-1}\cap\cE_j)
            \ge\frac12\PP(\cS_{j-1})-o(1).
\]
Iterating this and using that $t=\Delta^2+1$ is fixed, we obtain $\PP(\cS_t)\ge2^{-t}-o(1)$.
By Lemma~\ref{lem:norm}, we have $\PP(\cE_{t+1})=1-o(1)$.
By Lemma~\ref{lem:tile}(ii), with probability $1-o(1)$, \eqref{eq:col} holds for every $v\in V(G)$.
Hence all three events occur simultaneously with probability at least $2^{-t}-o(1)>0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:core}]
By Lemma~\ref{lem:intermediate}, we can fix a boundary packing and permutations $\pi_x$ such that steps $1,\ldots,t$ succeed, $\cE_{t+1}$ occurs, and \eqref{eq:col} holds for every $v\in V(G)$.
Then $\phi$ is an embedding of $F-T$ into $G[\mathcal C\setminus R]$.
Let $V'\supseteq\mathcal C$ be an arbitrary $N$-vertex set.
We show that $\phi$ can be extended to an embedding of $F$ into $G[V']$.
Write $k=|T|$, and denote by $U'$ the set of vertices of $V'$ that are not used by $\phi$.
Then $|U'|=N-(N-|T|)=k$ and $R\subseteq U'$.
Consider the bipartite graph $\Gamma'$ with bipartition $(T,U')$ in which $y\in T$ and $v\in U'$ are adjacent if and only if $v\in\CN(\phi(N_F(y)))$.
As $T$ is independent in $F$, it suffices to find a perfect matching in $\Gamma'$.

Denote by $W'$ the submatrix of $W_{t+1}$ formed by the columns in $U'$.
Then $W'(y,v)=p^{\Delta-k_y}$ if $yv\in E(\Gamma')$, and $W'(y,v)=0$ otherwise.
We first show that every row sum and every column sum of $W'$ is at least $\zeta^{\Delta+1}qk$.
For $y\in T$, the set $\phi(N_F(y))$ is typical by the invariant, and so it has at least $p^{k_y}n/(100\Delta^3)$ common neighbors in $R\subseteq U'$.
Hence
\[
 \sum_{v\in U'}W'(y,v)\ge p^{\Delta-k_y}\cdot\frac{p^{k_y}n}{100\Delta^3}=\frac{qn}{100\Delta^3}\ge\zeta^{\Delta+1}qk.
\]
For $v\in U'$, we only count the rows $y\in I$, where $N_F(y)=V(P_y)$ and $k_y=r_y$.
Then \eqref{eq:col} gives
\[
 \sum_{y\in T}W'(y,v)\ge\sum_{y\in I}p^{\Delta-r_y}\one_{\{\phi(V(P_y))\subseteq N(v)\}}\ge\zeta^{\Delta+1}qn\ge\zeta^{\Delta+1}qk.
\]

Next, we bound $\nu=\|W'-qJ\|/(qk)$.
Deleting columns does not increase the operator norm, and so $\|W'-qJ\|\le\|W_{t+1}-qJ\|$.
By \eqref{eq:norm} with $h=\Delta$ and $g=p$, we have
\[
 \nu\le\frac{K\bigl(\sqrt p\,\Lambda+\sqrt{qn\log n}\bigr)}{qk}
 \le3\Delta K\biggl(\kappa+\sqrt{\frac{\log n}{qn}}\biggr)<\frac{\zeta^{\Delta+1}}4,
\]
where the second inequality holds as $\sqrt p\,\Lambda\le\kappa qn$ and $k\ge n/(3\Delta)$, and the last holds by \eqref{eq:kappa} and $\frac{qn}{\log n}\to\infty$.

Suppose to the contrary that $\Gamma'$ has no perfect matching.
By Hall's theorem, there is a set $T_0\subseteq T$ whose neighborhood $U_0=N_{\Gamma'}(T_0)$ satisfies $|U_0|<|T_0|$.
Write $T_1=T\setminus T_0$ and $U_1=U'\setminus U_0$.
Then $|T_1|<|U_1|$, and $\Gamma'$ has no edges between $T_0$ and $U_1$.
All nonzero entries of $W'$ in the rows of $T_0$ lie in the columns of $U_0$.
Hence
\[
 \zeta^{\Delta+1}qk|T_0|\le\one_{T_0}^\top W'\one_{U_0}\le q|T_0||U_0|+\nu qk\sqrt{|T_0||U_0|}.
\]
Dividing by $q|T_0|$ and using $|U_0|<|T_0|$, we obtain $\zeta^{\Delta+1}k<|T_0|+\nu k$, and so $|T_0|>(\zeta^{\Delta+1}-\nu)k>\nu k$.
Similarly, all nonzero entries of $W'$ in the columns of $U_1$ lie in the rows of $T_1$, and we have
\[
 \zeta^{\Delta+1}qk|U_1|\le\one_{T_1}^\top W'\one_{U_1}\le q|T_1||U_1|+\nu qk\sqrt{|T_1||U_1|}.
\]
Dividing by $q|U_1|$ and using $|T_1|<|U_1|$, we obtain $|U_1|>(\zeta^{\Delta+1}-\nu)k>\nu k$.
On the other hand, all entries of $W'$ in the rows of $T_0$ and the columns of $U_1$ are zero.
It follows that
\[
 0=\one_{T_0}^\top W'\one_{U_1}\ge q|T_0||U_1|-\nu qk\sqrt{|T_0||U_1|},
\]
and so $\sqrt{|T_0||U_1|}\le\nu k$.
This contradicts $|T_0|>\nu k$ and $|U_1|>\nu k$.
Hence $\Gamma'$ has a perfect matching, and $G[V']$ contains a copy of $F$.

It remains to verify the properties of $\mathcal C$.
By the choice of the pools, we have $\mathcal C\subseteq L=L_G$, where $L_G$ is defined with respect to the original host graph.
Together with $|T|\ge\frac{n}{2(\Delta+1)}$, we obtain
\[
 |\mathcal C|\le N-\frac{|T|}4\le N-\frac{n}{8(\Delta+1)}.
\]
The above argument works for all pools $Z_0,\ldots,Z_t,R\subseteq L$ with properties (i) and (ii) in Lemma~\ref{lem:pools}.
By Lemma~\ref{lem:pools}, with probability $1-o(1)$, a uniformly random $N$-vertex subset $S$ of $V(G)$ contains such pools.
Their union is a set $\mathcal C(S)\subseteq S$ with the required properties.
In particular, such a set exists.
This completes the proof of Proposition~\ref{prop:core}.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:main}

In this section, we deduce Theorem~\ref{thm:main} from Proposition~\ref{prop:core} by handling the $K_{\Delta+1}$ components of the target graph separately.
If they cover at most half of the vertices, then we embed them greedily outside the set $\mathcal C$ from Proposition~\ref{prop:core}.
Otherwise, we embed the other components into a random subset of the host graph and apply Theorem~\ref{thm:morris} to the rest.
Throughout this section, $G$ is again the original host graph, and $\beta$ and $\eps$ are the parameters of Theorem~\ref{thm:main}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\setcounter{claim}{0}
Let $\eps_0$ be given by Proposition~\ref{prop:core}, and let $\eps_1$ be given by Theorem~\ref{thm:morris} with $r=\Delta+1$ and with $\frac a3$ in place of $a$.
Choose $n_0$ sufficiently large in terms of $a$ and $\Delta$.
We prove the theorem with
\[
 \eps=\min\Bigl\{\eps_0,\ \frac{\eps_1}2,\ \frac1{16\Delta(\Delta+1)},\ \frac1{2n_0}\Bigr\}.
\]
The singleton test gives $p\le\beta\le\eps p^\Delta n$, and hence $n\ge1/\eps>n_0$.
Let $F$ be a graph on at most $n$ vertices with $\Delta(F)\le\Delta$.
By adding isolated vertices, we may assume that $F$ has exactly $n$ vertices.
Denote by $k$ the number of $K_{\Delta+1}$ components of $F$, and by $F_0$ the union of all other components.
Then $N=|V(F_0)|$ satisfies $n=N+(\Delta+1)k$.
We distinguish two cases according to the value of $N$.

Suppose first that $N\ge n/2$.
Let $\mathcal C$ be the set obtained by applying Proposition~\ref{prop:core} to $F_0$.
We first embed the $K_{\Delta+1}$ components of $F$ outside $\mathcal C$.

\begin{claim}\label{cl:greedy}
Every set $U\subseteq V(G)$ with $|U|\ge\frac n{8(\Delta+1)}$ spans a copy of $K_{\Delta+1}$.
\end{claim}

\begin{proof}[Proof of Claim~\ref{cl:greedy}]
For every nonempty set $U'\subseteq V(G)$, bijumbledness gives $e_G(U',U')\ge p|U'|^2-\beta|U'|$.
Hence some vertex of $U'$ has at least $p|U'|-\beta$ neighbors in $U'$.
Set $U_0=U$.
For $j=0,1,\ldots,\Delta-2$, we choose a vertex $v_{j+1}\in U_j$ with at least $p|U_j|-\beta$ neighbors in $U_j$, and set $U_{j+1}=U_j\cap N_G(v_{j+1})$.
By induction on $j$ and $p\le1$, we have $|U_j|\ge\frac{p^jn}{8(\Delta+1)}-j\beta$ for every $0\le j\le\Delta-1$.
It follows that
\[
 p|U_j|-\beta\ge \frac{p^{j+1}n}{8(\Delta+1)}-(j+1)\beta
       \ge\Bigl(\frac1{8(\Delta+1)}-\Delta\eps\Bigr)p^\Delta n\ge\frac{p^\Delta n}{16(\Delta+1)}>0,
\]
where the third inequality holds as $\eps\le1/(16\Delta(\Delta+1))$.
So each step is possible, and $U_{\Delta-1}$ contains two adjacent vertices.
Together with $v_1,\ldots,v_{\Delta-1}$, they form a copy of $K_{\Delta+1}$ in $G[U]$.
This proves Claim~\ref{cl:greedy}.
\end{proof}

We choose $k$ disjoint copies of $K_{\Delta+1}$ outside $\mathcal C$ one after another.
Before each step, fewer than $(\Delta+1)k$ vertices have been used, and so at least $n-|\mathcal C|-(\Delta+1)k=N-|\mathcal C|\ge\frac{n}{8(\Delta+1)}$ vertices outside $\mathcal C$ are unused.
By Claim~\ref{cl:greedy}, they span a copy of $K_{\Delta+1}$.
Denote by $V'$ the set of the remaining $N$ vertices after all $k$ steps.
Then $\mathcal C\subseteq V'$, and $G[V']$ contains a copy of $F_0$ by Proposition~\ref{prop:core}.
Together with the $k$ copies of $K_{\Delta+1}$, this gives a copy of $F$ in $G$.

Suppose now that $N<n/2$.
Adding isolated vertices to $F_0$, we obtain a graph $F_1$ on $N_0=\lceil\frac n2\rceil$ vertices without $K_{\Delta+1}$ components.
Let $S$ be a uniformly random $N_0$-vertex subset of $V(G)$.
Applying Proposition~\ref{prop:core} to $F_1$, we see that, with probability $1-o(1)$, there is a set $\mathcal C(S)\subseteq S$ as in Proposition~\ref{prop:core}, and hence $G[S]$ contains a copy of $F_1$.
Moreover, every $v\in V(G)$ satisfies
\[
 \E|N_G(v)\setminus S|=\frac{n-N_0}nd_G(v)\ge\frac25d_G(v).
\]
Applying Lemma~\ref{lem:hyper} with $\rho=\E|N_G(v)\setminus S|-\frac13d_G(v)\ge\frac16\E|N_G(v)\setminus S|$, we obtain
\[
 \PP\Bigl(|N_G(v)\setminus S|\le\frac{d_G(v)}3\Bigr)\le\exp\Bigl(-\frac{\E|N_G(v)\setminus S|}{72}\Bigr)\le\exp\Bigl(-\frac{d_G(v)}{180}\Bigr)\le\exp\Bigl(-\frac{apn}{180}\Bigr).
\]
The inequality $qn\ge2^{-\Delta}n^{1/3}$ in \eqref{eq:scales} only involves $p$ and $n$, and so $pn\ge qn\ge2^{-\Delta}n^{1/3}$.
Then a union bound over $v$ shows that, with probability $1-o(1)$, every vertex $v\in V(G)$ has at least $\frac13d_G(v)$ neighbors outside $S$.
Hence we can fix a set $S$ with this property such that $G[S]$ contains a copy of $F_1$, and in particular a copy of $F_0$.
Deleting the $N$ vertices of this copy from $G$, we obtain a graph $G'$ on $n'=n-N=(\Delta+1)k>n/2$ vertices, which contains all vertices outside $S$.
Therefore,
\[
 \delta(G')\ge\frac{\delta(G)}3\ge\frac{apn}3\ge\frac a3pn'.
\]
As an induced subgraph of $G$, the graph $G'$ is $(p,\beta)$-bijumbled, and $\beta\le\eps p^\Delta n\le2\eps p^\Delta n'\le\eps_1p^\Delta n'$.
By Theorem~\ref{thm:morris}, $G'$ contains a $K_{\Delta+1}$-factor, which consists of $k$ disjoint copies of $K_{\Delta+1}$.
Together with the copy of $F_0$, this gives a copy of $F$ in $G$.
This completes the proof.
\end{proof}

\section{Concluding remarks}\label{sec:remarks}

In this paper, we proved Conjecture~\ref{conj:morris}.
As discussed in Section~\ref{sec:intro}, the bound on $\beta$ in Theorem~\ref{thm:main} is sharp up to a constant factor for $\Delta\in\{2,3\}$.
In both cases, the sharpness comes from optimally pseudorandom $K_{\Delta+1}$-free graphs.
For larger $\Delta$, this leads to the following problem.

\begin{problem}\label{prob:cliquefree}
For $\Delta\ge4$, construct $K_{\Delta+1}$-free $(n,d,\lambda)$-graphs with $d=\Theta\bigl(n^{1-\frac1{2\Delta-1}}\bigr)$ and $\lambda=O(\sqrt d)$.
\end{problem}

See~\cite{CFZ,FLS,KSsurvey,SSV} for background and~\cite{BIP} for related constructions.
A solution of Problem~\ref{prob:cliquefree} would show that the bound on $\beta$ in Theorem~\ref{thm:main} is also sharp up to a constant factor for the corresponding value of $\Delta$.
Indeed, for $p=d/n$, the condition on $d$ gives $\sqrt d=\Theta(p^\Delta n)$.
Hence such graphs have minimum degree $pn$ and are $(p,O(p^\Delta n))$-bijumbled, but they are not $\Delta$-universal, since they contain no copy of $K_{\Delta+1}$.

Graphs as in Problem~\ref{prob:cliquefree} would also have a consequence for Ramsey numbers.
If they exist for all sufficiently large $n$, then a result of Mubayi and Verstra\"ete~\cite[Corollary~2]{MV} gives $r(\Delta+1,t)=t^{\Delta+o(1)}$ as $t\to\infty$.
Here we may increase the upper bound $\lambda$ on the nontrivial eigenvalues such that it exceeds $(\log n)^2$ and is still $O(\sqrt d)$.

Universality has also been studied in the binomial random graph $G(n,p)$.
If $\Delta+1$ divides $n$, then every $\Delta$-universal graph on $n$ vertices contains a $K_{\Delta+1}$-factor.
Johansson, Kahn and Vu~\cite{JKV} proved that the threshold for a $K_{\Delta+1}$-factor in $G(n,p)$ has order $p^*_\Delta(n)=n^{-2/(\Delta+1)}(\log n)^{2/(\Delta^2+\Delta)}$.
Hence the threshold for $\Delta$-universality is at least of this order when $\Delta+1$ divides $n$.
Ferber, Kronenberg and Luh~\cite{FKL} showed that the two thresholds have the same order for $\Delta=2$.
Earlier bounds for general $\Delta$ can be found in~\cite{FKNP,DKRR,FN,CMMR}.
Recently, a preprint of Han and Zhan~\cite[Corollary~1.3]{HZ} reports that the threshold for $\Delta$-universality has order $p^*_\Delta(n)$ for every fixed $\Delta\ge2$.

\section*{Declaration on the use of AI}

The authors used generative AI tools to check proofs, to search the literature, and to draft and revise parts of the text.
All mathematical arguments, results and conclusions were carefully checked by the authors, who take full responsibility for the content of this paper.


\begin{thebibliography}{99}
\raggedright

\bibitem{AB}
M. Aigner and S. Brandt,
Embedding arbitrary graphs of maximum degree two,
J. Lond. Math. Soc. 48 (1993) 39--51.

\bibitem{ABHKPblowup}
P. Allen, J. B\"ottcher, H. H\`an, Y. Kohayakawa, and Y. Person,
Blow-up lemmas for sparse graphs,
Discrete Anal. 2025:8, 141 pp.

\bibitem{ABHKPpowers}
P. Allen, J. B\"ottcher, H. H\`an, Y. Kohayakawa, and Y. Person,
Powers of Hamilton cycles in pseudorandom graphs,
Combinatorica 37 (2017) 573--616.

\bibitem{Alon}
N. Alon,
Explicit Ramsey graphs and orthonormal labelings,
Electron. J. Combin. 1 (1994) Research Paper 12.

\bibitem{AF}
N. Alon and E. Fischer,
2-factors in dense graphs,
Discrete Math. 152 (1996) 13--23.

\bibitem{BL}
Y. Bilu and N. Linial,
Lifts, discrepancy and nearly optimal spectral gap,
Combinatorica 26 (2006) 495--519.

\bibitem{BIP}
A. Bishnoi, F. Ihringer, and V. Pepe,
A construction for clique-free pseudorandom graphs,
Combinatorica 40 (2020) 307--314.

\bibitem{BE}
B. Bollob\'as and S. E. Eldridge,
Packings of graphs and applications to computational complexity,
J. Combin. Theory Ser. B 25 (1978) 105--124.

\bibitem{CMMR}
M. Campos, P. Morris, R. Morris, and O. Riordan,
Universality in random graphs via containers,
arXiv:2612.11595 (2026).

\bibitem{Catlin}
P. A. Catlin,
Embedding subgraphs and coloring graphs under extremal degree conditions,
Ph.D. thesis, Ohio State University, 1976.

\bibitem{CFZ}
D. Conlon, J. Fox, and Y. Zhao,
Extremal results in sparse pseudorandom graphs,
Adv. Math. 256 (2014) 206--290.

\bibitem{CH}
K. Corr\'adi and A. Hajnal,
On the maximal number of independent circuits in a graph,
Acta Math. Acad. Sci. Hungar. 14 (1963) 423--439.

\bibitem{CSS}
B. Csaba, A. Shokoufandeh, and E. Szemer\'edi,
Proof of a conjecture of Bollob\'as and Eldridge for graphs of maximum degree three,
Combinatorica 23 (2003) 35--72.

\bibitem{DKRR}
D. Dellamonica Jr., Y. Kohayakawa, V. R\"odl, and A. Ruci\'nski,
An improved upper bound on the density of universal random graphs,
Random Structures Algorithms 46 (2015) 274--299.

\bibitem{DMMPS}
N. Dragani\'c, R. Montgomery, D. Munh\'a Correia, A. Pokrovskiy, and B. Sudakov,
Hamiltonicity of expanders: optimal bounds and applications,
Forum Math. Pi 14 (2026) e23.

\bibitem{FKL}
A. Ferber, G. Kronenberg, and K. Luh,
Optimal threshold for a random graph to be 2-universal,
Trans. Amer. Math. Soc. 372 (2019) 4239--4262.

\bibitem{FN}
A. Ferber and R. Nenadov,
Spanning universality in random graphs,
Random Structures Algorithms 53 (2018) 604--637.

\bibitem{FLS}
J. Fox, C. Lee, and B. Sudakov,
Chromatic number, clique subdivisions, and the conjectures of Haj\'os and Erd\H{o}s--Fajtlowicz,
Combinatorica 33 (2013) 181--197.

\bibitem{FKNP}
K. Frankston, J. Kahn, B. Narayanan, and J. Park,
Thresholds versus fractional expectation-thresholds,
Ann. of Math. 194 (2021) 475--495.

\bibitem{Golden}
S. Golden,
Lower bounds for the Helmholtz function,
Phys. Rev. 137 (1965) B1127--B1128.

\bibitem{HS}
A. Hajnal and E. Szemer\'edi,
Proof of a conjecture of P. Erd\H{o}s,
in: Combinatorial theory and its applications (Balatonf\"ured, 1969), Colloq. Math. Soc. J\'anos Bolyai 4, North-Holland, Amsterdam, 1970, pp. 601--623.

\bibitem{HIVM}
J. Han, F. Ihringer, and H. Van Maldeghem,
Optimally pseudorandom $K_4$-free graphs,
arXiv:2609.32461 (2026).

\bibitem{HKMP}
J. Han, Y. Kohayakawa, P. Morris, and Y. Person,
Clique-factors in sparse pseudorandom graphs,
European J. Combin. 82 (2019) 102999.

\bibitem{HKMP2}
J. Han, Y. Kohayakawa, P. Morris, and Y. Person,
Finding any given 2-factor in sparse pseudorandom graphs efficiently,
J. Graph Theory 96 (2021) 87--108.

\bibitem{HKP}
J. Han, Y. Kohayakawa, and Y. Person,
Near-perfect clique-factors in sparse pseudorandom graphs,
Combin. Probab. Comput. 30 (2021) 570--590.

\bibitem{HZ}
J. Han and F. Zhan,
Universality thresholds in random graphs via polynomial transfer,
arXiv:2612.26620 (2026).

\bibitem{JLR}
S. Janson, T. {\L}uczak, and A. Ruci\'nski,
Random graphs,
Wiley-Interscience, New York, 2000.

\bibitem{JKV}
A. Johansson, J. Kahn, and V. Vu,
Factors in random graphs,
Random Structures Algorithms 33 (2008) 1--28.

\bibitem{KLpacking}
J. Kim and H. Liu,
The Bollob\'as--Eldridge--Catlin conjecture holds asymptotically,
arXiv:2612.10346 (2026).

\bibitem{KH}
D. G. Kirkpatrick and P. Hell,
On the complexity of general graph factor problems,
SIAM J. Comput. 12 (1983) 601--609.

\bibitem{KSSblowup}
J. Koml\'os, G. N. S\'ark\"ozy, and E. Szemer\'edi,
Blow-up lemma,
Combinatorica 17 (1997) 109--123.

\bibitem{KSham}
M. Krivelevich and B. Sudakov,
Sparse pseudo-random graphs are Hamiltonian,
J. Graph Theory 42 (2003) 17--33.

\bibitem{KSsurvey}
M. Krivelevich and B. Sudakov,
Pseudo-random graphs,
in: More sets, graphs and numbers, Bolyai Soc. Math. Stud. 15, Springer, Berlin, 2006, pp. 199--262.

\bibitem{KSS}
M. Krivelevich, B. Sudakov, and T. Szab\'o,
Triangle factors in sparse pseudo-random graphs,
Combinatorica 24 (2004) 403--426.

\bibitem{LY}
J. Lin and H. Yang,
Packing sufficiently large graphs with one bounded maximum degree,
arXiv:2612.05794 (2026).

\bibitem{Morris}
P. Morris,
Clique factors in pseudorandom graphs,
J. Eur. Math. Soc. 27 (2025) 801--875.

\bibitem{MV}
D. Mubayi and J. Verstra\"ete,
A note on pseudorandom Ramsey graphs,
J. Eur. Math. Soc. 26 (2024) 153--161.

\bibitem{Nenadov}
R. Nenadov,
Triangle-factors in pseudorandom graphs,
Bull. Lond. Math. Soc. 51 (2019) 421--430.

\bibitem{SSV}
B. Sudakov, T. Szab\'o, and V. H. Vu,
A generalization of Tur\'an's theorem,
J. Graph Theory 49 (2005) 187--195.

\bibitem{Th1}
A. Thomason,
Pseudorandom graphs,
in: Random graphs '85 (Pozna\'n, 1985), North-Holland Math. Stud. 144, North-Holland, Amsterdam, 1987, pp. 307--331.

\bibitem{Th2}
A. Thomason,
Random graphs, strongly regular graphs and pseudorandom graphs,
in: Surveys in combinatorics 1987 (New Cross, 1987), London Math. Soc. Lecture Note Ser. 123, Cambridge Univ. Press, Cambridge, 1987, pp. 173--195.

\bibitem{Thompson}
C. J. Thompson,
Inequality with applications in statistical mechanics,
J. Math. Phys. 6 (1965) 1812--1813.

\end{thebibliography}
\end{document}